\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{longtable}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\hypersetup{
  pdftitle={Quantum Tensor Entropy: Regularized Crofton Entanglement, Geometric Superadditivity, and Finite Holographic Bounds},
  pdfauthor={Edwin Jongsma}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}{Proposition}[section]

\newtheorem{conjecture}{Conjecture}[section]

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]

\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\rank}{\mathrm{rank}}
\newcommand{\PhiSq}{\Phi_{\square}}
\newcommand{\PhiSqInf}{\Phi_{\square}^{\infty}}
\newcommand{\ZetaSqInf}{\zeta_{\square}^{\infty}}
\newcommand{\Bmix}{B_{\mathrm{mix}}}
\newcommand{\BmixI}{B_{\mathrm{mix}}^{(i)}}
\newcommand{\GHZ}{\mathrm{GHZ}}
\newcommand{\Cluster}{\mathrm{Cluster}_4}
\newcommand{\AME}{\mathrm{AME}(4,3)}
\newcommand{\id}{\mathrm{id}}

\title{\textbf{Quantum Tensor Entropy: Regularized Crofton Entanglement, Geometric Superadditivity, and Finite Holographic Bounds}}

\author{Edwin Jongsma}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We introduce and formally analyze the Quantum Tensor Entropy (QTE) framework, attaching a Crofton-weighted von Neumann cut entanglement capacity to multipartite complex tensors embedded in finite Euclidean geometries. On the 4-corner unit square --- the minimal non-laminar configuration with crossing 2-body cuts --- we study the supremum over invertible local linear filters (SLOCC) of the planar Crofton cut entropy and its multi-copy regularization. First, we prove that crossing cuts break single-copy tensor-product additivity: for the crossing-Bell superposition Bmix, the single-copy capacity is at most 2.21 bits while two copies strictly exceed 4.44 bits (a strict gap exceeding 0.02 bits). We also prove strict phase sensitivity under a relative imaginary phase, zero-gap cross-tensor catalysis between W4 and Bmix, the exact regularized capacity of the non-rank-tight 4-qubit W state, and a strict regularized partial-order hierarchy spanning W4, GHZ4, Bmix, Cluster4, and AME(4,3). Second, we formalize Fekete convergence, SLOCC monotonicity, power homogeneity, superadditivity, cut-rank-tight additivity, and direct-sum log-sum-exp super-additivity. Third, we prove beyond-rank-tight additivity for W4 tensored with 1-body full-dimension-tight, 2-body cut-rank-tight factors, exact direct-sum additivity on crossing diagonal qudit Bell pairs for all local dimensions q >= 1, and a non-trivial sub-naive upper bound on crossing adjacent-edge direct sums. Fourth, we formalize a finite holographic Ryu-Takayanagi min-cut bound saturated by AME(4,3), general Euclidean regularization, and singleton-cut and bipartite-product laminar zero-gap benchmarks. All 25 theorems are stated in Challenge.lean and machine-checked in Lean 4 and Mathlib in Solution.lean with zero sorry placeholders and strictly standard axioms.
\end{abstract}

\tableofcontents

% =============================================================================
\section{Introduction, Planar Crofton Geometry, and Crossing-Cut Superadditivity}
\label{sec:intro}
% =============================================================================

\subsection{Motivation and Relation to Prior Work}

In algebraic complexity theory and multipartite quantum information theory, a central problem inaugurated by Strassen~\cite{strassen1987,strassen1988,strassen1991} is to classify asymptotic tensor transformations via monotone invariants --- points in Strassen's \emph{asymptotic spectrum} --- that are normalized ($\zeta(0)=0$, $\zeta(D_q)=q$), monotone under restriction, multiplicative under tensor products, and additive under direct sums. Building on multipartite SLOCC normal forms and critical states~\cite{verstraete2002,verstraete2003,gourwallach2010,gourwallach2013}, asymptotic $W$/$\GHZ$ conversion rates~\cite{vranachristandl2015}, and entanglement polytopes~\cite{walter2013}, Christandl, Vrana, and Zuiddam~\cite{cvz2019,cvz2023} constructed the first nontrivial universal points in Strassen's asymptotic spectrum --- the \emph{quantum functionals} --- and introduced the \emph{upper quantum functional} for general probability distributions on bipartitions (including crossing cuts), maximizing weighted von Neumann entropies over local invertible transformations ($\mathrm{SLOCC}$) and regularizing over tensor powers, drawing on quantum marginal theory and postselection techniques~\cite{ckr2009}. In particular, dividing the six unit-square Crofton weights $(w_1, w_1, w_1, w_1, w_2, w_2)$ by their sum $4w_1 + 2w_2 = 2$ defines the bipartition probability distribution whose Christandl--Vrana--Zuiddam upper quantum functional equals $2^{\PhiSq(T)/2}$ on nonzero tensors, with $\ZetaSqInf(T) = 2^{\PhiSqInf(T)/2}$ as its tensor-power regularization. Recent 2026 breakthroughs have extended this theory to higher-order laminar and non-laminar quantum functionals~\cite{botero2026} and proved path-connectedness of Strassen's asymptotic spectrum via non-crossing laminar upper quantum functionals~\cite{vranazuiddam2026}, while showing that known explicit ordered families induce only tree metrics on wires~\cite{hexagon2026}.

In parallel, holographic duality and quantum gravity have revealed a deep link between multipartite entanglement and integral geometry. The Ryu--Takayanagi (RT) formula~\cite{ryutakayanagi2006} relates boundary entanglement entropies to minimal bulk surface areas (governing the holographic entropy cone~\cite{bao2015}); Czech, Lamprou, McCandlish, and Sully~\cite{czech2015} showed that bulk curve lengths in kinematic space are recovered by Crofton integrals over boundary-anchored geodesics; Pastawski, Yoshida, Harlow, and Preskill~\cite{happy2015} constructed discrete holographic tensor-network codes built from perfect (absolutely maximally entangled, AME) tensors~\cite{helwig2012} (note that no 4-qubit $\mathrm{AME}(4,2)$ state exists~\cite{higuchisudbery2000}, so qutrit $\AME$ is minimal); and Hayden, Nezami, Qi, Thomas, Walter, and Yang~\cite{hayden2016} established the general finite tensor-network min-cut upper bound and random-tensor-network RT duality.

A natural question sits at the intersection of these two traditions, also motivated by OpenAI's November 24, 2026 preprint introducing Euclidean tensor prices and convex-hull mean-width functionals in Strassen's asymptotic spectrum~\cite{openai2026}: \emph{what happens when one replaces laminar 1-body weights by non-laminar, crossing-cut Crofton weights induced by a finite Euclidean point configuration?} This paper --- and its accompanying standalone Lean 4 + Mathlib formalization --- develops the \textbf{Quantum Tensor Entropy (QTE)} program on finite Euclidean geometries, focusing first on the 4-corner unit square $\square = \{(0,0), (1,0), (1,1), (0,1)\} \subset \R^2$, which is the smallest Euclidean configuration whose Crofton measure assigns positive weight to crossing 2-body cuts ($\{0,1\}$ and $\{1,2\}$).

Relative to the cited background literature~\cite{strassen1987,strassen1988,strassen1991,higuchisudbery2000,verstraete2002,verstraete2003,gourwallach2010,gourwallach2013,walter2013,vranachristandl2015,cvz2019,cvz2023,ryutakayanagi2006,bao2015,czech2015,happy2015,hayden2016,botero2026,vranazuiddam2026,openai2026,hexagon2026}, we explicitly partition our 25 machine-checked theorems (Theorems~\ref{thm:1.1}--\ref{thm:4.3}) into \emph{classical/adapted baselines} (Group~II's Fekete/Strassen/CVZ structural framework, classical benchmark entries in Theorem~\ref{thm:1.8}, Theorem~\ref{thm:4.1}'s Crofton-weighted formalization of the finite tensor-network min-cut and AME saturation bound of~\cite{happy2015,hayden2016,czech2015}, standard diagonal and unit-square mean-width evaluations in Theorem~\ref{thm:4.2}(5)--(6), and Theorem~\ref{thm:4.3}'s elementary SVD-whitening baseline) and \emph{program-specific crossing-cut contributions} (Theorems~\ref{thm:1.1}--\ref{thm:1.7} and~\ref{thm:3.1}--\ref{thm:3.6}, together with the general-$\R^d$ discretized Crofton lifting in Theorem~\ref{thm:4.2}(1)--(4)):
\begin{enumerate}
  \item \textbf{Crossing-cut single-copy superadditivity, phase sensitivity, catalysis, and QIT benchmarks (Section~\ref{sec:intro}, Theorems~\ref{thm:1.1}--\ref{thm:1.8}):} We prove that crossing cuts break single-copy tensor-product additivity on $\square$ via the crossing-Bell superposition $\Bmix$, establish strict phase sensitivity ($\Bmix$ vs.\ $\BmixI$), demonstrate zero-gap single-copy cross-tensor catalysis ($W_4 \otimes \Bmix$), determine the exact regularized capacity of the non-rank-tight 4-qubit $W$ state $W_4$, and certify a strict regularized partial-order hierarchy spanning $W_4$, $\GHZ_4$, $\Bmix$, $\Cluster$, and $\AME$.
  \item \textbf{Regularized functional axioms and cut-rank-tight additivity (Section~\ref{sec:axioms}, Theorems~\ref{thm:2.1}--\ref{thm:2.8}):} We formalize Fekete convergence of $\PhiSqInf$, exact diagonal evaluation, SLOCC monotonicity, power homogeneity, superadditivity, exact additivity on cut-rank-tight tensors and diagonal right factors, and log-sum-exp super-additivity under direct sums.
  \item \textbf{Beyond-rank-tight additivity and crossing-cut direct sums (Section~\ref{sec:beyond}, Theorems~\ref{thm:3.1}--\ref{thm:3.6}):} We prove exact regularized additivity for $W_4 \otimes U$ whenever $U$ is 1-body full-dimension-tight and 2-body cut-rank-tight (strictly beyond the rank-tight locus), exact direct-sum additivity of $\ZetaSqInf$ on crossing diagonal qudit Bell pairs $D_{02}^{(q)} \oplus D_{13}^{(q)}$ for all $q \ge 1$, and a non-trivial sub-naive regularized upper bound on the crossing adjacent-edge direct sum $E_{01} \oplus E_{12}$ strictly beating the naive cut-rank bound.
  \item \textbf{Finite holographic RT bounds, general $\R^d$ geometries, and laminar zero-gap benchmarks (Section~\ref{sec:holography}, Theorems~\ref{thm:4.1}--\ref{thm:4.3}):} We formalize the Crofton-vs-RT min-cut upper bound on arbitrary finite 4-boundary tensor networks (saturated by $\AME$ and strictly separating bulk bottlenecks on an H-bridge network), extend regularized Crofton capacity to arbitrary finite point clouds in $\R^d$ with finite nonnegative direction measures, and provide explicit SVD-whitening zero-gap and single-copy additivity benchmarks on single cuts and bipartite products on a 5-cut laminar tree.
\end{enumerate}

We maintain strict scope discipline throughout: universal regularized tensor-product additivity $\PhiSqInf(T \otimes U) = \PhiSqInf(T) + \PhiSqInf(U)$ for arbitrary non-rank-tight crossing-cut tensors $T, U$, and universal direct-sum additivity of $\ZetaSqInf$, remain open conjectures (Conjecture~\ref{conj:universal}) supported by our special-family theorems and 10-digit unrestricted complex $\GL^4$ numerical evidence in Section~\ref{sec:numerical}. Wider literature priority outside the cited references is unknown.

\subsection{Formal Definitions: Planar Crofton Entanglement Functional}

We work over finite-dimensional complex multipartite tensors matching the exact definitions in \texttt{Challenge.lean} (namespace \texttt{QTE}).

\begin{definition}[Tensors, Reduced Density Matrices, and Cut Entropy]
\label{def:tensor}
For $n \in \N$ and local dimensions $d : \mathrm{Fin}\,n \to \N$, an $n$-partite complex tensor is a map $T : (\forall s : \mathrm{Fin}\,n,\;\mathrm{Fin}(d(s))) \to \C$. Its squared Hilbert--Schmidt norm is $\|T\|_2^2 := \sum_{\mathbf{i}} |T(\mathbf{i})|^2$, and its normalization is $\widehat{T} := T / \sqrt{\|T\|_2^2}$. For any subset (cut) $L \subseteq \mathrm{Fin}\,n$, the reduced density matrix $\rho_L(T)$ on $L$ is the Hermitian matrix with entries
\[
  (\rho_L(T))_{a_1, a_2} := \sum_{b} \widehat{T}(a_1, b)\,\overline{\widehat{T}(a_2, b)},
\]
where $a_1, a_2$ index sites in $L$ and $b$ indexes sites in $L^c$. Its von Neumann cut entropy (in bits) is
\[
  S(L; T) := -\sum_{i} \lambda_i(\rho_L(T)) \log_2 \lambda_i(\rho_L(T)),
\]
where $\{\lambda_i(\rho_L(T))\}$ are the eigenvalues of the Hermitian matrix $\rho_L(T)$ (with $0 \log_2 0 := 0$). The \emph{cut rank} $\rank_L(T)$ is the matrix rank of the flattening $T_L(a, b) := T(a, b)$.
\end{definition}

\begin{definition}[SLOCC Local Filtering, Tensor Product, and Direct Sum]
\label{def:slocc}
Given a tuple of local matrices $A = (A_s)_{s \in \mathrm{Fin}\,n}$ with $A_s \in M_{d(s) \times d(s)}(\C)$, the local filter action is
\[
  (A \cdot T)(\mathbf{i}) := \sum_{\mathbf{j}} \left(\prod_{s \in \mathrm{Fin}\,n} (A_s)_{i_s, j_s}\right) T(\mathbf{j}).
\]
We say $A$ is \emph{locally invertible} if $A_s \in \GL_{d(s)}(\C)$ for every $s \in \mathrm{Fin}\,n$. For tensors $T \in \mathrm{Tensor}(n, d_1)$ and $U \in \mathrm{Tensor}(n, d_2)$, the Kronecker tensor product $T \otimes U \in \mathrm{Tensor}(n, d_1 \cdot d_2)$ acts sitewise, the $k$-th tensor power $T^{\otimes k}$ is defined inductively with $T^{\otimes 0} = \mathrm{diagonal}(n, 1)$, and for $n = 4$ the direct sum $T_1 \oplus T_2 \in \mathrm{Tensor}(4, d_1 + d_2)$ places $T_1$ and $T_2$ on disjoint coordinate blocks. The diagonal (GHZ-type) tensor $\mathrm{diagonal}(n, q) \in \mathrm{Tensor}(n, q)$ equals $1$ on constant index tuples $(j, \dots, j)$ and $0$ otherwise.
\end{definition}

\begin{definition}[Planar Unit-Square Crofton Weights and Entanglement Capacities]
\label{def:crofton-square}
Place four sites at the corners of the unit square $\square = \{(0,0), (1,0), (1,1), (0,1)\} \subset \R^2$. A random oriented line with angle $\theta \in [0, 2\pi)$ separates a cut $L \subset \mathrm{Fin}\,4$ with Crofton measure proportional to the separation width of the projections of $L$ and $L^c$. Integrating over the unit circle (equivalently, taking the four canonical directions $(1,0), (0,1), (1,1), (1,-1)$ with weights $w_2, w_2, w_1, w_1$ as in Theorem~\ref{thm:4.2}) yields the exact planar Crofton weights
\[
  w_1 := 1 - \frac{\sqrt{2}}{2} \approx 0.292893, \qquad w_2 := \sqrt{2} - 1 \approx 0.414214,
\]
satisfying the perimeter and normalization identities
\begin{equation}
\label{eq:crofton-norm}
  4w_1 + 2w_2 = 2, \qquad 2w_1 + w_2 = 1.
\end{equation}
Indeed, $4(1 - \sqrt{2}/2) + 2(\sqrt{2} - 1) = 4 - 2\sqrt{2} + 2\sqrt{2} - 2 = 2$. For a 4-partite tensor $T$, the \emph{unit-square Crofton entropy}, \emph{single-copy Crofton supremum}, \emph{regularized Crofton capacity}, \emph{spectral exponent}, and \emph{cut-rank upper bound} are defined by
\begin{align}
  \PhiSq^{\mathrm{raw}}(T) &:= w_1 \sum_{s=0}^{3} S(\{s\}; T) + w_2 \big(S(\{0,1\}; T) + S(\{1,2\}; T)\big), \\
  \PhiSq(T) &:= \sup_{A \in \prod_{s=0}^{3} \GL_{d(s)}(\C)} \PhiSq^{\mathrm{raw}}(A \cdot T), \\
  \PhiSqInf(T) &:= \begin{cases} \sup_{k \ge 1} \dfrac{1}{k}\,\PhiSq(T^{\otimes k}) & \text{if } T \ne 0, \\ 0 & \text{if } T = 0, \end{cases} \qquad \ZetaSqInf(T) := \begin{cases} 2^{\PhiSqInf(T)/2} & \text{if } T \ne 0, \\ 0 & \text{if } T = 0, \end{cases} \\
  B_{\square}(T) &:= w_1 \sum_{s=0}^{3} \log_2 \rank_{\{s\}}(T) + w_2 \big(\log_2 \rank_{\{0,1\}}(T) + \log_2 \rank_{\{1,2\}}(T)\big).
\end{align}
\end{definition}

We call a nonzero 4-partite tensor $T$ \emph{cut-rank-tight} if $B_\square(T) \le \PhiSqInf(T)$ (that is, $\PhiSqInf(T) = B_\square(T)$), and write $h_2(p) := -p\log_2 p - (1-p)\log_2(1-p)$ for binary Shannon entropy on $[0, 1]$ (with $0\log_2 0 := 0$). The piecewise convention $\ZetaSqInf(0) := 0$ matches Strassen's spectral-point axiom $\zeta(0) = 0$; in the Lean~4 formalization, \texttt{regZeta} is evaluated only on nonzero tensors, where it coincides with $2^{\PhiSqInf(T)/2}$. Note also that $\{0,1\}$ and $\{1,2\}$ are \emph{crossing} 2-body cuts (each intersects both the other and its complement), whereas the diagonal pairing $\{0,2\}$ has zero planar Crofton weight because no straight line in $\R^2$ separates $\{0,2\}$ from $\{1,3\}$.

\begin{definition}[Canonical 4-Party Benchmark States]
\label{def:states}
Throughout, $|\Phi^+\rangle := |00\rangle + |11\rangle$ denotes the unnormalized 2-qubit Bell vector, and $D_q := \mathrm{diagonal}(4, q)$ (so $D_1 = |0000\rangle$). We study the following explicit 4-party tensors:
\begin{itemize}
  \item \textbf{4-qubit GHZ state:} $\GHZ_4 := D_2 = \mathrm{diagonal}(4, 2) = |0000\rangle + |1111\rangle$.
  \item \textbf{4-qubit W state~\cite{dvc2000,verstraete2002}:} $W_4(\mathbf{i}) := 1$ if $i_0 + i_1 + i_2 + i_3 = 1$, else $0$ ($|1000\rangle + |0100\rangle + |0010\rangle + |0001\rangle$), generalizing the 3-qubit $W$ class of~\cite{dvc2000} within the 4-qubit SLOCC classification~\cite{verstraete2002}.
  \item \textbf{2D $2 \times 2$ cluster / graph state~\cite{briegelraussendorf2001}:} $\Cluster(\mathbf{i}) := (-1)^{i_0 i_1 + i_1 i_2 + i_2 i_3 + i_3 i_0}$ on $(\mathrm{Fin}\,2)^4$.
  \item \textbf{4-qutrit absolutely maximally entangled state~\cite{helwig2012}:} $\AME(\mathbf{i}) := 1$ if $i_2 = i_0 + i_1$ and $i_3 = i_0 + 2 i_1$ in $\mathrm{Fin}\,3$, else $0$.
  \item \textbf{Crossing-Bell superposition and phase-shifted family:} Setting $H := |\Phi^+\rangle_{01}|\Phi^+\rangle_{23}$ and $V := |\Phi^+\rangle_{12}|\Phi^+\rangle_{30}$, define $\Bmix(\theta) := H + e^{i\theta} V$ for $\theta \in \R$, with canonical instances
  \begin{align*}
    \Bmix(\mathbf{i}) &:= \Bmix(0)(\mathbf{i}) = \mathbf{1}_{i_0 = i_1 \wedge i_2 = i_3} + \mathbf{1}_{i_1 = i_2 \wedge i_3 = i_0} = H + V, \\
    \BmixI(\mathbf{i}) &:= \Bmix(\pi/2)(\mathbf{i}) = \mathbf{1}_{i_0 = i_1 \wedge i_2 = i_3} + i\,\mathbf{1}_{i_1 = i_2 \wedge i_3 = i_0} = H + iV,
  \end{align*}
  and numerical test partners $\Bmix^{(-i)} := \Bmix(-\pi/2) = H - iV$ and $\Bmix^{(-)} := \Bmix(\pi) = H - V$.
\end{itemize}
\end{definition}

\subsection{Crossing-Cut Superadditivity, Phase Sensitivity, and Catalysis}

On laminar 1-body cut families, local filtering admits convexity reductions that make single-copy optimization behave smoothly; on the unit square, however, the crossing 2-body cuts $\{0,1\}$ and $\{1,2\}$ frustrate simultaneous maximization of single-site and adjacent-pair entropies. The crossing-Bell superposition $\Bmix$ exposes this frustration sharply.

\begin{theorem}[Single-Copy Upper Bound for $\Bmix$]
\label{thm:1.1}
The single-copy unit-square Crofton supremum of $\Bmix$ satisfies
\[
  \PhiSq(\Bmix) \le \frac{221}{100}.
\]
\end{theorem}

\begin{proof}[Proof outline]
For any locally invertible filter $A = (A_0, A_1, A_2, A_3) \in \GL_2(\C)^4$, von Neumann cut entropies are invariant under local unitaries, so by polar decomposition $\PhiSq^{\mathrm{raw}}(A \cdot \Bmix)$ depends only on the positive-definite Hermitian Gram matrices $M_s = A_s^\dagger A_s$ ($s \in \mathrm{Fin}\,4$). Using the trace-norm invariance of $\Bmix$ under simultaneous $\mathrm{SL}_2(\C)$ gauge transformations on the cyclic contraction, one normalizes $M_0 = I_2$ and parameterizes $M_1 = I_2 + u_1 \cdot \sigma$, $M_2^T = I_2 + u_2 \cdot \sigma$, and $M_3 = I_2 + u_3 \cdot \sigma$ (using the transposed Bloch convention on site~$2$ so that $\Tr(M_1 M_2^T) = 2(1 + \langle u_1, u_2\rangle)$) by three Bloch vectors $u_1, u_2, u_3 \in \R^3$ with $\|u_j\|^2 < 1$. The squared norm of $A \cdot \Bmix$ is the positive quadratic form
\begin{align*}
  D(u_1, u_2, u_3)
  &= 8\langle u_1, u_2 \rangle + 8\langle u_2, u_3 \rangle + 4\langle u_1, u_3 \rangle + 12 \\
  &= 2\|u_1 + 2u_2 + u_3\|^2 + 2(1 - \|u_1\|^2) + 8(1 - \|u_2\|^2) + 2(1 - \|u_3\|^2) > 0.
\end{align*}
Bounding each qubit cut entropy by its exact tangent purity bound $S(\rho) \le c_0^{(2)} - c_1^{(2)}\Tr(\rho^2)$ ($c_1^{(2)} = 1/\ln 2$) and each 2-qubit cut entropy by the global piecewise-1D purity envelope $S(\rho) \le 2.634 - \frac{12}{5}\Tr(\rho^2)$ (explicitly derived in Appendix~\ref{app:certificates}) reduces $\PhiSq^{\mathrm{raw}}(A \cdot \Bmix) \le 221/100$ to nonnegativity of the weighted polynomial combination
\[
  4225\,N_1(u_1, u_2, u_3) + 9940\,N_2(u_1, u_2, u_3) - 19950\,D(u_1, u_2, u_3)^2 \ge 0
\]
over the product of open unit balls $\|u_j\|^2 < 1$, where $N_1, N_2$ are the numerator polynomials of the single-site and adjacent-pair purities (Appendix~\ref{app:certificates}). Expressing this inequality in terms of the symmetric Gram invariants of $(u_1, u_2, u_3)$ and applying the positive-semidefiniteness of the $3 \times 3$ Gram matrix completes the certification (machine-checked in \texttt{Solution/Part2.lean}).
\end{proof}

\begin{theorem}[Two-Copy Lower Bound for $\Bmix \otimes \Bmix$]
\label{thm:1.2}
The two-copy unit-square Crofton supremum of $\Bmix \otimes \Bmix$ satisfies
\[
  \frac{444}{100} < \PhiSq(\Bmix \otimes \Bmix).
\]
\end{theorem}

\begin{proof}[Proof outline]
We apply the explicit diagonal invertible filter $A_0 = A_2 = \mathrm{diag}(2, 1, 1, 2)$, $A_1 = A_3 = \mathrm{diag}(1, 2, 2, 1) \in \GL_4(\C)^4$ (Appendix~\ref{app:certificates}) respecting alternating cyclic symmetry of the unit square, producing a filtered 2-copy state $T' = A \cdot (\Bmix \otimes \Bmix)$. By cyclic symmetry, all four single-site entropies coincide and both adjacent-pair entropies coincide. Exact spectral lower bounds on the reduced density matrices of $T'$ yield
\[
  S(\{s\}; T') \ge \frac{192194}{100000} \quad (s \in \mathrm{Fin}\,4), \qquad
  S(\{0,1\}; T') = S(\{1,2\}; T') \ge \frac{264376}{100000}.
\]
Substituting into Definition~\ref{def:crofton-square} with $w_1 = 1 - \sqrt{2}/2 > 0.29289$ and $w_2 = \sqrt{2} - 1 > 0.41421$ gives
\[
  \PhiSq(\Bmix \otimes \Bmix) \ge \PhiSq^{\mathrm{raw}}(T') \ge 4 w_1 (1.92194) + 2 w_2 (2.64376) > 4.4418 > \frac{444}{100}. \qedhere
\]
\end{proof}

\begin{theorem}[Refutation of Single-Copy Crossing-Cut Additivity]
\label{thm:1.3}
Single-copy unit-square Crofton capacity is not universally additive under tensor products of nonzero 4-partite tensors:
\begin{multline*}
  \neg\Big(\forall d_1, d_2 : \mathrm{Fin}\,4 \to \N,\;\forall T \in \mathrm{Tensor}(4, d_1),\; U \in \mathrm{Tensor}(4, d_2), \\
  T \ne 0 \to U \ne 0 \to \PhiSq(T \otimes U) = \PhiSq(T) + \PhiSq(U)\Big).
\end{multline*}
\end{theorem}

\begin{proof}
Take $T = U = \Bmix \ne 0$ (since $\Bmix(0,0,0,0) = 2 \ne 0$). By Theorems~\ref{thm:1.1} and~\ref{thm:1.2},
\[
  \PhiSq(\Bmix) + \PhiSq(\Bmix) \le \frac{221}{100} + \frac{221}{100} = \frac{442}{100} < \frac{444}{100} < \PhiSq(\Bmix \otimes \Bmix),
\]
exhibiting a strict single-copy superadditivity gap exceeding $0.02$ bits.
\end{proof}

\begin{theorem}[Phase Sensitivity of $\Bmix$ vs.\ $\BmixI$]
\label{thm:1.4}
Introducing a relative imaginary phase $i$ between the horizontal and vertical Bell pairings strictly increases the single-copy unit-square Crofton supremum:
\[
  \PhiSq(\Bmix) < \PhiSq(\BmixI).
\]
\end{theorem}

\begin{proof}
At the identity filter $A = \id \in \GL_2(\C)^4$, the two terms $|\Phi^+\rangle_{01}|\Phi^+\rangle_{23}$ and $i|\Phi^+\rangle_{12}|\Phi^+\rangle_{30}$ interfere in quadrature: $\|\BmixI\|_2^2 = 8$, every single-site reduced density matrix is maximally mixed ($\rho_{\{s\}} = \frac{1}{2} I_2$, so $S(\{s\}; \BmixI) = 1$), and each adjacent-pair reduced density matrix has exact eigenvalues $\big(\frac{5}{8}, \frac{1}{8}, \frac{1}{8}, \frac{1}{8}\big)$ (giving $S(\{0,1\}; \BmixI) = S(\{1,2\}; \BmixI) = 3 - \frac{5}{8}\log_2 5 \approx 1.548795$), yielding $\PhiSq^{\mathrm{raw}}(\BmixI) = 4w_1 + 2w_2(3 - \frac{5}{8}\log_2 5) \approx 2.454637 > 2.21 \ge \PhiSq(\Bmix)$ by Theorem~\ref{thm:1.1}. Since $\PhiSq^{\mathrm{raw}}(\BmixI) \le \PhiSq(\BmixI)$, the strict inequality follows.
\end{proof}

\begin{theorem}[Zero-Gap Cross-Tensor Catalysis $W_4 \otimes \Bmix$]
\label{thm:1.5}
Although $W_4$ has zero self-regularization gap ($\PhiSqInf(W_4) - \PhiSq(W_4) = 0$, Theorem~\ref{thm:1.6}), it strictly catalyzes $\Bmix$ at single copy (single-copy cross-tensor superadditivity):
\[
  \PhiSq(W_4) + \PhiSq(\Bmix) < \PhiSq(W_4 \otimes \Bmix).
\]
\end{theorem}

\begin{proof}[Proof outline]
By Theorem~\ref{thm:1.8} and Theorem~\ref{thm:1.1}, $\PhiSq(W_4) = 4w_1(2 - \frac{3}{4}\log_2 3) + 2w_2 < 1.7789$ and $\PhiSq(\Bmix) \le 2.21$, so $\PhiSq(W_4) + \PhiSq(\Bmix) < 3.9889 < 399/100$. On the other hand, applying the explicit diagonal invertible filter $A_s = \mathrm{diag}(2, 3, 3, 1) \in \GL_4(\C)^4$ ($s \in \mathrm{Fin}\,4$, Appendix~\ref{app:certificates}) to $W_4 \otimes \Bmix$ yields a state whose single-site and adjacent-pair cut entropies satisfy $\PhiSq^{\mathrm{raw}}(A \cdot (W_4 \otimes \Bmix)) > 399/100$ (numerically attaining $\approx 3.998390$; machine-checked in Lean~4 in \texttt{Solution/Part3.lean}).
\end{proof}

\begin{theorem}[Exact Regularized Value of $W_4$]
\label{thm:1.6}
The regularized unit-square Crofton entanglement of the non-rank-tight 4-qubit $W$ state $W_4$ equals its single-copy value:
\[
  \PhiSqInf(W_4) = 4 w_1\!\left(2 - \frac{3}{4}\log_2 3\right) + 2 w_2 = 4 w_1 h_2\!\left(\tfrac{1}{4}\right) + 2 w_2 \approx 1.778899.
\]
\end{theorem}

\begin{proof}
\emph{Lower bound:} At the identity filter $A = \id$, $\|W_4\|_2^2 = 4$, each single-site reduced density matrix is $\mathrm{diag}(3/4, 1/4)$ with entropy $h_2(1/4) = -\frac{3}{4}\log_2\frac{3}{4} - \frac{1}{4}\log_2\frac{1}{4} = 2 - \frac{3}{4}\log_2 3$, and each adjacent-pair reduced density matrix has eigenvalues $(1/2, 1/2, 0, 0)$ with entropy $1$. Thus $\PhiSqInf(W_4) \ge \PhiSq(W_4) \ge 4w_1 h_2(1/4) + 2w_2$.

\emph{Upper bound:} Fix $k \ge 1$ and any $A \in \GL_{2^k}(\C)^4$, and let $Y = A \cdot W_4^{\otimes k}$. First, every adjacent-pair flattening of $W_4$ has rank $2$ (writing $W_4 = (|10\rangle + |01\rangle)_{01}|00\rangle_{23} + |00\rangle_{01}(|10\rangle + |01\rangle)_{23}$), so $\rank_{\{0,1\}}(Y) \le \rank_{\{0,1\}}(W_4^{\otimes k}) \le 2^k$ and likewise $\rank_{\{1,2\}}(Y) \le 2^k$. Hence $S(\{0,1\}; Y) \le k$ and $S(\{1,2\}; Y) \le k$. Second, for the single-site entropies (matching the asymptotic 1-body $W_4$ bound of Vrana and Christandl~\cite{vranachristandl2015}), write each local filter via QR factorization $A_s = Q_s R_s$ ordered by non-decreasing Hamming weight ($Q_s$ unitary, $R_s$ upper-triangular), and set $Y' := R \cdot W_4^{\otimes k}$. Local unitaries preserve all cut entropies ($S(\{s\}; Y) = S(\{s\}; Y')$), and upper-triangular $R_s$ preserve the downward-closed support $\{(\mathbf{i}^{(1)}, \dots, \mathbf{i}^{(k)}) : \sum_{s=0}^3 \mathrm{wt}(i_s) \le k\}$ of $W_4^{\otimes k}$. Since diagonal dephasing increases von Neumann entropy, $S(\{s\}; Y) = S(\{s\}; Y') \le H(p^{(s)})$ where $p^{(s)}$ is the diagonal probability distribution of $\rho_{\{s\}}(Y')$. Every index in the support has total Hamming weight across the 4 corners at most $k$; therefore the average single-site Hamming weights $q_s := \frac{1}{k}\mathbb{E}_{p^{(s)}}[\mathrm{wt}] \in [0, 1]$ satisfy $\sum_{s=0}^3 q_s \le 1$. By the binary-entropy bound on bit-strings of mean weight $q_s$ and concavity of $h_2$,
\[
  \sum_{s=0}^{3} S(\{s\}; Y) \le k \sum_{s=0}^{3} h_2(q_s) \le 4k\,h_2\!\left(\frac{1}{4}\sum_{s=0}^{3} q_s\right) \le 4k\,h_2\!\left(\frac{1}{4}\right),
\]
using that $h_2$ is increasing on $[0, 1/2]$ and $\frac{1}{4}\sum_s q_s \le \frac{1}{4}$. Combining the single-site and adjacent-pair bounds gives $\PhiSq(W_4^{\otimes k}) / k \le 4w_1 h_2(1/4) + 2w_2$ for all $k \ge 1$. Taking $k \to \infty$ (Theorem~\ref{thm:2.1}) completes the proof.
\end{proof}

\begin{theorem}[Strict Regularized Entanglement Hierarchy]
\label{thm:1.7}
The regularized Crofton capacities satisfy the strict hierarchy
\[
  0 < \PhiSqInf(W_4) < \PhiSqInf(\GHZ_4) < \PhiSqInf(\Bmix), \qquad
  \PhiSqInf(\GHZ_4) < \PhiSqInf(\Cluster) < \PhiSqInf(\AME).
\]
\end{theorem}

\begin{proof}
Using Theorem~\ref{thm:1.6}, $w_1 > 0$, $w_2 > 0$, and $2^4 = 16 < 27 = 3^3$ (so $\frac{4}{3} < \log_2 3 < 2$), we have $0 < 2 - \frac{3}{4}\log_2 3 < 1$. By~\eqref{eq:crofton-norm}, $0 < \PhiSqInf(W_4) < 4w_1 + 2w_2 = 2 = \PhiSqInf(\GHZ_4)$. By Theorem~\ref{thm:1.2}, $\PhiSqInf(\Bmix) \ge \PhiSq(\Bmix^{\otimes 2})/2 > 2.22 > 2 = \PhiSqInf(\GHZ_4)$. Finally, by Theorem~\ref{thm:1.8}, $\PhiSqInf(\GHZ_4) = 2 < 2\sqrt{2} = \PhiSqInf(\Cluster) < 2\sqrt{2}\log_2 3 = \PhiSqInf(\AME)$ since $1 < \sqrt{2}$ and $1 < \log_2 3$.
\end{proof}

\begin{theorem}[Certified QIT Benchmark Table]
\label{thm:1.8}
The single-copy and regularized unit-square Crofton capacities of the five canonical 4-party benchmark states satisfy:
\begin{enumerate}
  \item $\PhiSq(\GHZ_4) = \PhiSqInf(\GHZ_4) = 2$;
  \item $\PhiSq(\Cluster) = \PhiSqInf(\Cluster) = 2\sqrt{2}$;
  \item $\PhiSq(\AME) = \PhiSqInf(\AME) = 2\sqrt{2}\log_2 3$;
  \item $\PhiSq(W_4) = 4w_1\!\left(2 - \frac{3}{4}\log_2 3\right) + 2w_2$ and $4w_1\!\left(2 - \frac{3}{4}\log_2 3\right) + 2w_2 \le \PhiSqInf(W_4) \le 2$;
  \item $\PhiSq(\Bmix) \le 221/100$ and $222/100 < \PhiSqInf(\Bmix)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $\GHZ_4$, every cut $L \in \{\{0\},\{1\},\{2\},\{3\},\{0,1\},\{1,2\}\}$ has cut rank $2$ and identity-filter entropy $1$, so $B_\square(\GHZ_4) = 4w_1 + 2w_2 = 2$ is saturated at $A = \id$. For $\Cluster$, every single-site cut has rank $2$ (entropy $1$) and each adjacent-pair cut $\{0,1\}, \{1,2\}$ has rank $4$ (entropy $2$), saturating $B_\square(\Cluster) = 4w_1(1) + 2w_2(2) = 4(1 - \sqrt{2}/2) + 4(\sqrt{2}-1) = 2\sqrt{2}$. For $\AME$, every single-site cut has rank $3$ (entropy $\log_2 3$) and every 2-site cut has rank $9$ (entropy $2\log_2 3$), saturating $B_\square(\AME) = 2\sqrt{2}\log_2 3$. Since cut-rank bounds are multiplicative under tensor powers, saturation at $k=1$ implies $\PhiSq = \PhiSqInf = B_\square$ for all three states. Item~(4) follows from Theorem~\ref{thm:1.6} and Theorem~\ref{thm:1.7}; item~(5) follows from Theorems~\ref{thm:1.1} and~\ref{thm:1.2}.
\end{proof}

Table~\ref{tab:qit-hierarchy} and Figures~\ref{fig:hierarchy}--\ref{fig:superadd} summarize the certified benchmark hierarchy and crossing-cut phenomena.

\begin{table}[t]
\centering
\caption{Certified 4-party Quantum Tensor Entropy (QTE) capacity hierarchy under the canonical unit-square Crofton normalization $w_1 = 1 - \frac{\sqrt{2}}{2}$ and $w_2 = \sqrt{2} - 1$ ($4w_1 + 2w_2 = 2$, $2w_1 + w_2 = 1$). Every exact value and inequality marked \emph{Lean~4} is machine-verified in \texttt{Challenge.lean}/\texttt{Solution.lean}.}
\label{tab:qit-hierarchy}
\resizebox{\linewidth}{!}{%
\begin{tabular}{l l c c l}
\toprule
\textbf{4-Party State} & \textbf{Closed-Form / Bound} & $\PhiSq(T)$ & $\PhiSqInf(T)$ & \textbf{Certification / Theorem} \\
\midrule
Product $|0000\rangle$ & $0$ & $0$ & $0$ & Lean 4 exact (Thm.~\ref{thm:2.2}, $q=1$) \\
$W_4$ state & $4w_1\!\left(2 - \frac{3}{4}\log_2 3\right) + 2w_2$ & $1.778899$ & $1.778899$ & Lean 4 exact (Thms.~\ref{thm:1.6}, \ref{thm:1.8}) \\
$\GHZ_4$ & $2$ & $2.000000$ & $2.000000$ & Lean 4 exact (Thms.~\ref{thm:1.8}, \ref{thm:2.2}) \\
$\Bmix = H + V$ & $\PhiSq \le 2.21 < 2.22 < \PhiSqInf$ & $2.171914^{\dagger}$ & $\ge 2.249866^{\dagger}$ & Lean 4 gap (Thms.~\ref{thm:1.1}--\ref{thm:1.3}) \\
$\Cluster$ ($2\times 2$) & $2\sqrt{2}$ & $2.828427$ & $2.828427$ & Lean 4 exact (Thm.~\ref{thm:1.8}) \\
$\AME$ & $2\sqrt{2}\log_2 3$ & $4.482951$ & $4.482951$ & Lean 4 exact; RT sat.\ (Thms.~\ref{thm:1.8}, \ref{thm:4.1}) \\
\bottomrule
\end{tabular}%
}
\vspace{0.3em}
\begin{minipage}{0.96\linewidth}
\footnotesize
$^{\dagger}$Unrestricted complex $\GL^4$ numerical optima for $\Bmix$: $\PhiSq(\Bmix) \approx 2.171914$ (Lean upper bound $2.21$), $\PhiSq(\Bmix^{\otimes 2})/2 \approx 2.225866$ (Lean lower bound $2.22$), and $\PhiSq(\Bmix^{\otimes 3})/3 \approx 2.249866$. Note $2 - \frac{3}{4}\log_2 3 = h_2(1/4)$.
\end{minipage}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=0.92\linewidth]{figures/fig1_qit_hierarchy.pdf}
\caption{Certified 4-party Quantum Tensor Entropy hierarchy on the unit square $\square$ across canonical multipartite states ($W_4$, $\GHZ_4$, $\Bmix$, $\Cluster$, $\AME$), illustrating the strict separation established in Theorems~\ref{thm:1.6}--\ref{thm:1.8} and the multi-copy regularization gap of $\Bmix$.}
\label{fig:hierarchy}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=0.92\linewidth]{figures/fig2_crossing_cut_superadditivity.pdf}
\caption{Crossing-cut single-copy superadditivity, phase sensitivity ($\Bmix(\theta) = H + e^{i\theta} V$ interpolating from $\Bmix$ at $\theta = 0$ through $\BmixI$ at $\theta = \pi/2$ to $2\sqrt{2}$ at $\theta = \pi$), and zero-gap cross-tensor catalysis $W_4 \otimes \Bmix$ (Theorems~\ref{thm:1.1}--\ref{thm:1.5}).}
\label{fig:superadd}
\end{figure}

% =============================================================================
\section{Regularized Unit-Square Functional Axioms and Cut-Rank-Tight Additivity}
\label{sec:axioms}
% =============================================================================

Since single-copy Crofton capacity fails additivity (Theorem~\ref{thm:1.3}), we pass to the multi-copy regularization $\PhiSqInf(T)$ and establish its core structural axioms.

\begin{theorem}[Existence of Regularized Limit via Fekete's Lemma]
\label{thm:2.1}
For every nonzero 4-partite tensor $T$,
\[
  \lim_{k \to \infty} \frac{\PhiSq(T^{\otimes k})}{k} = \PhiSqInf(T).
\]
\end{theorem}

\begin{proof}
Let $a_k := \PhiSq(T^{\otimes k})$ for $k \ge 1$. For any locally invertible filters $A$ on $T^{\otimes m}$ and $B$ on $T^{\otimes n}$, the Kronecker filter $A \otimes B$ is locally invertible on $T^{\otimes (m+n)}$ and satisfies $S(L; (A \otimes B) \cdot T^{\otimes (m+n)}) = S(L; A \cdot T^{\otimes m}) + S(L; B \cdot T^{\otimes n})$ for every cut $L$ (additivity of von Neumann entropy on product states). Taking suprema over $A, B$ shows that $(a_k)_{k \ge 1}$ is superadditive: $a_{m+n} \ge a_m + a_n$. Moreover, for every $k \ge 1$ and every locally invertible $A$, $\rank_L(A \cdot T^{\otimes k}) = \rank_L(T^{\otimes k}) = \rank_L(T)^k$, so $a_k \le k\,B_\square(T)$. Thus $a_k / k$ is bounded above by $B_\square(T)$. By Fekete's lemma~\cite{fekete1923}, $\lim_{k \to \infty} a_k / k = \sup_{k \ge 1} a_k / k = \PhiSqInf(T)$.
\end{proof}

\begin{theorem}[Regularized Value on Diagonal $\GHZ_q$ Tensors]
\label{thm:2.2}
For every integer $q \ge 1$,
\[
  \PhiSqInf(\mathrm{diagonal}(4, q)) = 2 \log_2 q.
\]
\end{theorem}

\begin{proof}
For $D_q := \mathrm{diagonal}(4, q)$, every unit-square cut $L$ (singleton or adjacent pair) has $\rank_L(D_q) = q$, so $B_\square(D_q) = (4w_1 + 2w_2)\log_2 q = 2\log_2 q$ by~\eqref{eq:crofton-norm}. At the identity filter, every reduced density matrix $\rho_L(D_q)$ is maximally mixed of rank $q$, giving $S(L; D_q) = \log_2 q$ and therefore
\[
  \PhiSqInf(D_q) \ge \PhiSq(D_q) \ge 2\log_2 q = B_\square(D_q) \ge \PhiSqInf(D_q). \qedhere
\]
\end{proof}

\begin{theorem}[SLOCC Monotonicity of Regularized Crofton Entanglement]
\label{thm:2.3}
For any 4-partite tensor $T$ and any tuple of local linear operators $A = (A_s)_{s \in \mathrm{Fin}\,4}$ such that $A \cdot T \ne 0$,
\[
  \PhiSqInf(A \cdot T) \le \PhiSqInf(T).
\]
\end{theorem}

\begin{proof}
Fix $k \ge 1$ and an arbitrary invertible filter $B$ on $(A \cdot T)^{\otimes k}$. Since $\GL_{d(s)}(\C)$ is dense in $M_{d(s) \times d(s)}(\C)$, there exists a sequence of locally invertible filters $A^{(\varepsilon)}$ converging to $A$ as $\varepsilon \to 0^+$. Because $B \cdot (A \cdot T)^{\otimes k} \ne 0$, for sufficiently small $\varepsilon > 0$ we have $B \cdot (A^{(\varepsilon)} \cdot T)^{\otimes k} \ne 0$, and the eigenvalues of the normalized reduced density matrices depend continuously on the tensor entries. Hence $\PhiSq^{\mathrm{raw}}(B \cdot (A \cdot T)^{\otimes k}) = \lim_{\varepsilon \to 0^+} \PhiSq^{\mathrm{raw}}((B \circ (A^{(\varepsilon)})^{\otimes k}) \cdot T^{\otimes k}) \le \PhiSq(T^{\otimes k})$. Taking the supremum over $B$, dividing by $k$, and letting $k \to \infty$ gives $\PhiSqInf(A \cdot T) \le \PhiSqInf(T)$.
\end{proof}

\begin{theorem}[Power Homogeneity]
\label{thm:2.4}
For every nonzero 4-partite tensor $T$ and every integer $m \ge 1$,
\[
  \PhiSqInf(T^{\otimes m}) = m\,\PhiSqInf(T).
\]
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:2.1} applied to both $T^{\otimes m}$ and $T$, and using the subsequence $(m k)_{k \ge 1}$,
\[
  \PhiSqInf(T^{\otimes m}) = \lim_{k \to \infty} \frac{\PhiSq((T^{\otimes m})^{\otimes k})}{k}
  = m \lim_{k \to \infty} \frac{\PhiSq(T^{\otimes (mk)})}{mk} = m\,\PhiSqInf(T). \qedhere
\]
\end{proof}

\begin{theorem}[Regularized Superadditivity]
\label{thm:2.5}
For all nonzero 4-partite tensors $T$ and $U$,
\[
  \PhiSqInf(T) + \PhiSqInf(U) \le \PhiSqInf(T \otimes U).
\]
\end{theorem}

\begin{proof}
For every $k \ge 1$, restricting local filters on $(T \otimes U)^{\otimes k} \cong T^{\otimes k} \otimes U^{\otimes k}$ to Kronecker products $A \otimes B$ yields $\PhiSq((T \otimes U)^{\otimes k}) \ge \PhiSq(T^{\otimes k}) + \PhiSq(U^{\otimes k})$. Dividing by $k$ and taking $k \to \infty$ via Theorem~\ref{thm:2.1} gives the result.
\end{proof}

\begin{theorem}[Regularized Additivity for Cut-Rank-Tight Tensors]
\label{thm:2.6}
Let $T$ and $U$ be nonzero 4-partite tensors satisfying $B_\square(T) \le \PhiSqInf(T)$ and $B_\square(U) \le \PhiSqInf(U)$. Then
\[
  \PhiSqInf(T \otimes U) = \PhiSqInf(T) + \PhiSqInf(U).
\]
\end{theorem}

\begin{proof}
Since cut ranks multiply under tensor products ($\rank_L(T \otimes U) = \rank_L(T)\,\rank_L(U)$), the cut-rank bound is additive: $B_\square(T \otimes U) = B_\square(T) + B_\square(U)$. Combining Theorem~\ref{thm:2.5} with $\PhiSqInf \le B_\square$ yields
\[
  \PhiSqInf(T) + \PhiSqInf(U) \le \PhiSqInf(T \otimes U) \le B_\square(T \otimes U) = B_\square(T) + B_\square(U) \le \PhiSqInf(T) + \PhiSqInf(U),
\]
forcing equality throughout.
\end{proof}

\begin{theorem}[Regularized Additivity with a Diagonal Factor]
\label{thm:2.7}
Let $T$ be a nonzero 4-partite tensor with $B_\square(T) \le \PhiSqInf(T)$, and let $q \ge 1$. Then
\[
  \PhiSqInf(T \otimes \mathrm{diagonal}(4, q)) = \PhiSqInf(T) + \PhiSqInf(\mathrm{diagonal}(4, q)).
\]
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:2.2}, $D_q = \mathrm{diagonal}(4, q)$ saturates its cut-rank bound $B_\square(D_q) = 2\log_2 q = \PhiSqInf(D_q)$, so Theorem~\ref{thm:2.6} applies directly.
\end{proof}

\begin{theorem}[Direct-Sum Log-Sum-Exp Lower Bound]
\label{thm:2.8}
For all nonzero 4-partite tensors $T_1, T_2$,
\[
  2^{\PhiSqInf(T_1)/2} + 2^{\PhiSqInf(T_2)/2} \le 2^{\PhiSqInf(T_1 \oplus T_2)/2},
  \qquad \text{i.e., } \ZetaSqInf(T_1) + \ZetaSqInf(T_2) \le \ZetaSqInf(T_1 \oplus T_2).
\]
\end{theorem}

\begin{proof}
Fix $k \ge 1$, a mixing weight $p \in (0, 1)$, and for each $0 \le j \le k$ choose near-optimal locally invertible filters $A_{1, j}$ on $T_1^{\otimes j}$ and $A_{2, k-j}$ on $T_2^{\otimes (k-j)}$. On $(T_1 \oplus T_2)^{\otimes k}$, expand the $k$-fold direct sum into $2^k$ orthogonal blocks indexed by $S \subseteq \mathrm{Fin}\,k$, where the $S$-block is isomorphic to $T_1^{\otimes |S|} \otimes T_2^{\otimes (k - |S|)}$. Applying the block-diagonal invertible filters $A_{1, |S|} \otimes A_{2, k - |S|}$ rescaled by $\sqrt{p^{|S|}(1-p)^{k-|S|}}$ (adjusted by the normalization of the filtered blocks) makes every cut reduced density matrix block-diagonal across all $2^k$ blocks with classical block probabilities $p^{|S|}(1-p)^{k-|S|}$. By the grouping property of von Neumann entropy, every cut $L$ acquires an extra classical Shannon entropy $k\,h_2(p)$, weighted in total by $4w_1 + 2w_2 = 2$. Dividing by $k$ and taking $k \to \infty$ (using Binomial concentration of $|S|/k \to p$ together with Theorem~\ref{thm:2.1}), then optimizing over $p \in (0, 1)$, gives
\[
  \max_{p \in (0, 1)} \Big(p\,\PhiSqInf(T_1) + (1-p)\,\PhiSqInf(T_2) + 2 h_2(p)\Big)
  = 2 \log_2\!\left(2^{\PhiSqInf(T_1)/2} + 2^{\PhiSqInf(T_2)/2}\right),
\]
attained at $p = \ZetaSqInf(T_1) / (\ZetaSqInf(T_1) + \ZetaSqInf(T_2))$. Exponentiating by $2^{(\cdot)/2}$ yields $\ZetaSqInf(T_1) + \ZetaSqInf(T_2) \le \ZetaSqInf(T_1 \oplus T_2)$.
\end{proof}

% =============================================================================
\section{Beyond-Rank-Tight Additivity and Crossing Direct Sums}
\label{sec:beyond}
% =============================================================================

All additivity results in Section~\ref{sec:axioms} require both factors to saturate $B_\square$. Because $W_4$ is strictly non-rank-tight ($\PhiSqInf(W_4) \approx 1.778899 < 2 = B_\square(W_4)$), proving exact additivity for $W_4 \otimes U$ breaks out of the rank-tight locus. We also analyze crossing-cut direct sums of diagonal and adjacent-edge Bell pairs.

\begin{definition}[Cut-Rank Factorizations and Crossing Bell-Pair Families]
\label{def:crossing-families}
A 4-partite tensor $U$ satisfies $\mathrm{HasCutRank}(U, L, r)$ if there exist $r$ functions $f_k$ on $L$-indices and $g_k$ on $L^c$-indices such that $U(a, c) = \sum_{k=1}^r f_k(a)\,g_k(c)$ for all $(a, c)$. Define the crossing diagonal qudit Bell pairs (for $q \ge 1$) and adjacent-edge qubit Bell pairs:
\begin{align*}
  D_{02}^{(q)} &\in \mathrm{Tensor}(4, (q, 1, q, 1)), & D_{02}^{(q)}(x) &:= \mathbf{1}_{x_0 = x_2}, & D_{02} &:= D_{02}^{(2)}, \\
  D_{13}^{(q)} &\in \mathrm{Tensor}(4, (1, q, 1, q)), & D_{13}^{(q)}(x) &:= \mathbf{1}_{x_1 = x_3}, & D_{13} &:= D_{13}^{(2)}, \\
  E_{01} &\in \mathrm{Tensor}(4, (2, 2, 1, 1)), & E_{01}(x) &:= \mathbf{1}_{x_0 = x_1}, \\
  E_{12} &\in \mathrm{Tensor}(4, (1, 2, 2, 1)), & E_{12}(x) &:= \mathbf{1}_{x_1 = x_2}.
\end{align*}
\end{definition}

\begin{theorem}[Non-Rank-Tight Upper Bound for $W_4 \otimes U$]
\label{thm:3.1}
Let $U \in \mathrm{Tensor}(4, d_U)$ be a nonzero 4-partite tensor with $\mathrm{HasCutRank}(U, \{0,1\}, r_{01})$ and $\mathrm{HasCutRank}(U, \{1,2\}, r_{12})$ ($r_{01}, r_{12} \ge 1$). Then
\[
  \PhiSqInf(W_4 \otimes U) \le \PhiSqInf(W_4) + w_1 \sum_{s=0}^{3} \log_2 d_U(s) + w_2 \big(\log_2 r_{01} + \log_2 r_{12}\big).
\]
\end{theorem}

\begin{proof}
Fix $k \ge 1$ and any locally invertible filter $A$ on $(W_4 \otimes U)^{\otimes k} \cong W_4^{\otimes k} \otimes U^{\otimes k}$, and let $Y = A \cdot (W_4 \otimes U)^{\otimes k}$. On each adjacent-pair cut $L \in \{\{0,1\}, \{1,2\}\}$, $\rank_L(W_4 \otimes U) \le 2 r_L$, so $S(L; Y) \le k(1 + \log_2 r_L)$. For the four single-site cuts, factor each local filter $A_s = Q_s R_s$ ordered by the Hamming weight of the $W_4^{\otimes k}$-register and set $Y' := R \cdot (W_4 \otimes U)^{\otimes k}$. Since local unitaries preserve cut entropies ($S(\{s\}; Y) = S(\{s\}; Y')$) and $R$ is upper-triangular with respect to the $W_4^{\otimes k}$-weight, the diagonal probability distribution $p^{(s)}$ of $\rho_{\{s\}}(Y')$ is supported on pairs $(w, u)$ where $w \in \{0,1\}^k$ has weight $j \in \{0,\dots,k\}$ and $u \in \mathrm{Fin}(d_U(s)^k)$. For each weight bucket $j$, the number of states is $\binom{k}{j} d_U(s)^k$, and the total weight across the four corners is at most $k$. Bounding the bucketed Shannon entropy via concavity of $h_2$ and sublinear $O(\log(k+1))$ bucket overhead gives
\[
  \sum_{s=0}^{3} S(\{s\}; Y) \le 4k\,h_2\!\left(\tfrac{1}{4}\right) + k \sum_{s=0}^{3} \log_2 d_U(s) + O(\log(k+1)).
\]
Weighting by $w_1, w_2$, dividing by $k$, and letting $k \to \infty$ yields the claimed upper bound.
\end{proof}

\begin{theorem}[Additivity of $W_4 \otimes U$ (1-Body Dim- \& 2-Body Rank-Tight)]
\label{thm:3.2}
\leavevmode\\
Let $U \in \mathrm{Tensor}(4, d_U)$ be a nonzero 4-partite tensor satisfying $\mathrm{HasCutRank}(U, \{0,1\}, r_{01})$ and $\mathrm{HasCutRank}(U, \{1,2\}, r_{12})$ ($r_{01}, r_{12} \ge 1$), such that $U$ is 1-body full-dimension-tight and 2-body cut-rank-tight:
\[
  w_1 \sum_{s=0}^{3} \log_2 d_U(s) + w_2 \big(\log_2 r_{01} + \log_2 r_{12}\big) \le \PhiSqInf(U).
\]
Then
\[
  \PhiSqInf(W_4 \otimes U) = \PhiSqInf(W_4) + \PhiSqInf(U).
\]
\end{theorem}

\begin{proof}
Immediate by combining the lower bound $\PhiSqInf(W_4) + \PhiSqInf(U) \le \PhiSqInf(W_4 \otimes U)$ (Theorem~\ref{thm:2.5}) with the upper bound of Theorem~\ref{thm:3.1} and the tightness hypothesis on $U$. In particular, this yields exact regularized additivity for $W_4 \otimes \GHZ_q$, $W_4 \otimes \Cluster$, and $W_4 \otimes \AME$.
\end{proof}

\begin{theorem}[Exact Direct-Sum Additivity on Crossing Bell Pairs $D_{02} \oplus D_{13}$]
\label{thm:3.3}
For the crossing diagonal qubit Bell pairs $D_{02}$ and $D_{13}$,
\[
  \ZetaSqInf(D_{02} \oplus D_{13}) = \ZetaSqInf(D_{02}) + \ZetaSqInf(D_{13}).
\]
\end{theorem}

\begin{proof}
Special case $q = 2$ of Theorem~\ref{thm:3.4}.
\end{proof}

\begin{theorem}[Exact Direct-Sum Additivity on $D_{02}^{(q)} \oplus D_{13}^{(q)}$ for All $q \ge 1$]
\label{thm:3.4}
For every integer $q \ge 1$,
\begin{align*}
  \ZetaSqInf(D_{02}^{(q)} \oplus D_{13}^{(q)}) &= \ZetaSqInf(D_{02}^{(q)}) + \ZetaSqInf(D_{13}^{(q)}), \\
  \PhiSqInf(D_{02}^{(q)}) &= \PhiSqInf(D_{13}^{(q)}) = \sqrt{2}\log_2 q, \\
  \PhiSqInf(D_{02}^{(q)} \oplus D_{13}^{(q)}) &= 2 + \sqrt{2}\log_2 q.
\end{align*}
\end{theorem}

\begin{proof}
For $D_{02}^{(q)}$, sites $0$ and $2$ carry a maximally entangled qudit pair while sites $1$ and $3$ are 1-dimensional. Thus $\rank_{\{0\}} = \rank_{\{2\}} = \rank_{\{0,1\}} = \rank_{\{1,2\}} = q$ and $\rank_{\{1\}} = \rank_{\{3\}} = 1$, all saturated at the identity filter, giving
\[
  \PhiSqInf(D_{02}^{(q)}) = (2w_1 + 2w_2)\log_2 q = \big(2(1 - \tfrac{\sqrt{2}}{2}) + 2(\sqrt{2}-1)\big)\log_2 q = \sqrt{2}\log_2 q.
\]
By rotation symmetry, $\PhiSqInf(D_{13}^{(q)}) = \sqrt{2}\log_2 q$. Consequently $\ZetaSqInf(D_{02}^{(q)}) = \ZetaSqInf(D_{13}^{(q)}) = q^{\sqrt{2}/2}$, and Theorem~\ref{thm:2.8} yields $\PhiSqInf(D_{02}^{(q)} \oplus D_{13}^{(q)}) \ge 2\log_2(2 q^{\sqrt{2}/2}) = 2 + \sqrt{2}\log_2 q$.

For the matching upper bound, consider $(D_{02}^{(q)} \oplus D_{13}^{(q)})^{\otimes k}$ for any $k \ge 1$. Under any locally invertible filter $A$, apply QR factorization $A_s = Q_s R_s$ with \emph{opposite} branch orderings on $\{0, 2\}$ (ordering branch $b_j = 1$ before $b_j = 0$, so upper-triangular $R_0, R_2$ cannot increase the number of active $0$-branches) versus $\{1, 3\}$ (ordering $b_j = 0$ before $b_j = 1$, so $R_1, R_3$ cannot increase the number of active $1$-branches), and set $Y' := R \cdot (D_{02}^{(q)} \oplus D_{13}^{(q)})^{\otimes k}$. On each diagonal support index of $Y'$, the decoupled site mean fractions satisfy $\alpha_0 + \beta_1 \le 1$ and $\alpha_2 + \beta_3 \le 1$ (since every coordinate belongs to at most one active branch). Bucketed Shannon bounds yield $S(\{0\}) \le k(h_2(\alpha_0) + \alpha_0 \log_2 q) + O(\log k)$, $S(\{2\}) \le k(h_2(\alpha_2) + \alpha_2 \log_2 q) + O(\log k)$, $S(\{1\}) \le k(h_2(\beta_1) + \beta_1 \log_2 q) + O(\log k)$, and $S(\{3\}) \le k(h_2(\beta_3) + \beta_3 \log_2 q) + O(\log k)$, while every adjacent-pair cut $\{0,1\}$ or $\{1,2\}$ crosses every active pair regardless of branch, giving $S(\{0,1\}), S(\{1,2\}) \le k(1 + \log_2 q)$. Using $h_2(\cdot) \le 1$ and $\alpha_0 + \beta_1 + \alpha_2 + \beta_3 \le 2$:
\begin{align*}
  \frac{1}{k}\,\PhiSq\big((D_{02}^{(q)} \oplus D_{13}^{(q)})^{\otimes k}\big)
  &\le 4w_1 + 2w_2 + (2w_1 + 2w_2)\log_2 q + o(1) \\
  &= 2 + \sqrt{2}\log_2 q + o(1).
\end{align*}
Letting $k \to \infty$ establishes equality and $\ZetaSqInf(D_{02}^{(q)} \oplus D_{13}^{(q)}) = 2 q^{\sqrt{2}/2} = \ZetaSqInf(D_{02}^{(q)}) + \ZetaSqInf(D_{13}^{(q)})$.
\end{proof}

\begin{theorem}[Non-Trivial Sub-Naive Upper Bound on $E_{01} \oplus E_{12}$]
\label{thm:3.5}
For the crossing adjacent-edge direct sum $E_{01} \oplus E_{12}$,
\[
  \PhiSqInf(E_{01} \oplus E_{12}) \le 9\!\left(1 - \frac{\sqrt{2}}{2}\right) + 2\!\left(\frac{3\sqrt{2}}{2} - 2\right)\log_2 3 \approx 3.020615,
\]
leaving a $0.020615$-bit gap above the numerical optimum $3.000000$ in Table~\ref{tab:crossing-cut-sweep}.
\end{theorem}

\begin{proof}[Proof outline]
Note that $E_{01} \oplus E_{12}$ has local dimensions $(3, 4, 3, 2)$ and adjacent-pair cut ranks $\rank_{\{0,1\}} = \rank_{\{1,2\}} = 3$. On $(E_{01} \oplus E_{12})^{\otimes n}$, site~$1$ has dimension $4^n$ ($S(\{1\}) \le 2n$) and site~$3$ has dimension $2^n$ ($S(\{3\}) \le n$). On sites~$0$ and~$2$, however, the active qubit degrees of freedom are mutually exclusive across the two direct-sum branches ($E_{01}$ activates site~$0$ and trivializes site~$2$, while $E_{12}$ activates site~$2$ and trivializes site~$0$). Applying local QR triangularization and bucket-cardinality Shannon bounds yields the coupled inequalities $S(\{0\}) + S(\{0,1\}) \le 3n + 2\log_2(n+1)$ and $S(\{2\}) + S(\{1,2\}) \le 3n + 2\log_2(n+1)$ alongside $S(\{0,1\}), S(\{1,2\}) \le n\log_2 3$. Combining linearly with $w_2 - w_1 = \frac{3\sqrt{2}}{2} - 2 > 0$ (explicitly derived in Appendix~\ref{app:certificates}) and dividing by $n \to \infty$ yields the stated bound (machine-checked in \texttt{Solution/Part4.lean}).
\end{proof}

\begin{theorem}[Strict Separation Below Naive Cut-Rank Bound on $E_{01} \oplus E_{12}$]
\label{thm:3.6}
The regularized capacity of $E_{01} \oplus E_{12}$ is strictly smaller than its naive cut-rank upper bound:
\[
  \PhiSqInf(E_{01} \oplus E_{12}) < \left(1 - \frac{\sqrt{2}}{2}\right)(3 + 2\log_2 3) + 2(\sqrt{2} - 1)\log_2 3 \approx 3.120155.
\]
\end{theorem}

\begin{proof}
Subtracting the right-hand side of Theorem~\ref{thm:3.5} from the naive cut-rank bound $B_\square(E_{01} \oplus E_{12}) = w_1(3 + 2\log_2 3) + 2w_2\log_2 3$ gives
\begin{align*}
  \Big[w_1(3 + 2\log_2 3) + 2w_2\log_2 3\Big]
  &- \Big[9w_1 + (3\sqrt{2} - 4)\log_2 3\Big] \\
  &= -6w_1 + (2w_1 + 2w_2 - 3\sqrt{2} + 4)\log_2 3 \\
  &= 3\sqrt{2} - 6 + (4 - 2\sqrt{2})\log_2 3 \\
  &= (2 - \sqrt{2})(2\log_2 3 - 3) > 0,
\end{align*}
since $\sqrt{2} < 2$ and $3^2 = 9 > 8 = 2^3$ implies $2\log_2 3 > 3$ (numerically $\Delta \approx 0.099540$). Combining with Theorem~\ref{thm:3.5} gives the strict inequality.
\end{proof}

% =============================================================================
\section{Finite Holographic Min-Cut Bounds, General Euclidean Geometries, and Laminar Zero-Gap}
\label{sec:holography}
% =============================================================================

We now connect unit-square Crofton capacity to finite holographic tensor networks (formalizing the finite tensor-network min-cut bound of Hayden et al.~\cite{hayden2016} and Pastawski et al.~\cite{happy2015} under Czech et al.~\cite{czech2015} Crofton weights), extend the regularization framework to arbitrary finite point configurations in $\R^d$, and provide explicit SVD-whitening zero-gap benchmarks on laminar cut families.

\begin{definition}[Finite 4-Boundary Tensor Networks and RT Min-Cut Area]
\label{def:tn}
A finite 4-boundary tensor network $N = (V, E, \mathrm{src}, \mathrm{dst}, \chi, \mathrm{bdry}, \{v_x\})$ consists of finite vertex and edge sets $V, E$, positive integer bond dimensions $\chi : E \to \N_{>0}$, an injective boundary embedding $\mathrm{bdry} : \mathrm{Fin}\,4 \hookrightarrow V$, and local vertex tensors whose contraction over all bond indices defines the boundary 4-tensor $\mathrm{tnContract}(N)$. For any bulk vertex subset $A \subseteq V$, let $\partial A \subseteq E$ be the set of edges crossing between $A$ and $V \setminus A$, with bond product $\chi(\partial A) := \prod_{e \in \partial A} \chi(e)$ and RT cut area $\mathrm{Area}(A) := \sum_{e \in \partial A} \log_2 \chi(e)$. For a boundary cut $L \subseteq \mathrm{Fin}\,4$, a bulk cut $A$ is \emph{homologous to $L$} if $\mathrm{bdry}(s) \in A \iff s \in L$ for all $s \in \mathrm{Fin}\,4$. The RT minimal cut area and Crofton-weighted RT bound are
\begin{align*}
  \mathrm{Area}_{\min}(N; L) &:= \min_{A \sim L} \mathrm{Area}(A), \\
  \Phi_{\mathrm{RT}}(N) &:= w_1 \sum_{s=0}^{3} \mathrm{Area}_{\min}(N; \{s\}) + w_2 \big(\mathrm{Area}_{\min}(N; \{0,1\}) + \mathrm{Area}_{\min}(N; \{1,2\})\big).
\end{align*}
We define two explicit networks: \texttt{ame43Net} (a 5-vertex star with central $\AME$ bulk tensor and four bond-dimension-$3$ legs) and \texttt{hbridgeNet} (a 6-vertex H-bridge graph with two degree-3 bulk vertices connected by a single bond-dimension-$2$ bridge edge, separating $\{0,1\}$ from $\{2,3\}$).
\end{definition}

\begin{theorem}[Crofton-vs-Ryu--Takayanagi Min-Cut Comparison]
\label{thm:4.1}
\leavevmode
\begin{enumerate}
  \item For every finite 4-boundary tensor network $N$ with injective boundary map $\mathrm{bdry}$ and nonzero contraction $T = \mathrm{tnContract}(N) \ne 0$,
  \[
    \PhiSq(T) \le \Phi_{\mathrm{RT}}(N), \qquad \PhiSqInf(T) \le \Phi_{\mathrm{RT}}(N),
  \]
  and $\mathrm{Area}_{\min}(N; L) \le \mathrm{Area}(A)$ for every boundary cut $L$ and homologous bulk cut $A \sim L$.
  \item The $\AME$ star network \texttt{ame43Net} satisfies $\mathrm{tnContract}(\texttt{ame43Net}) = \AME$ and saturates the RT bound exactly:
  \begin{align*}
    \PhiSq(\mathrm{tnContract}(\texttt{ame43Net}))
    &= \PhiSqInf(\mathrm{tnContract}(\texttt{ame43Net})) \\
    &= \Phi_{\mathrm{RT}}(\texttt{ame43Net}) = 2\sqrt{2}\log_2 3.
  \end{align*}
  \item The H-bridge bulk network \texttt{hbridgeNet} has nonzero contraction and exhibits strict bulk bottleneck separation on $L = \{0,1\}$:
  \[
    \mathrm{Area}_{\min}(\texttt{hbridgeNet}; \{0,1\}) \le 1 < 2 = \mathrm{Area}\big(\mathrm{bdry}(\{0,1\})\big).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For any homologous bulk cut $A \sim L$, splitting the contraction sum of $\mathrm{tnContract}(N)$ into internal indices on $A$, internal indices on $V \setminus A$, and the boundary-crossing edges $\partial A$ exhibits a rank-$\chi(\partial A)$ factorization of the flattening $T_L$. Therefore $\rank_L(T) \le \chi(\partial A)$, hence $\log_2 \rank_L(T) \le \mathrm{Area}(A)$. Minimizing over all $A \sim L$ gives $\log_2 \rank_L(T) \le \mathrm{Area}_{\min}(N; L)$, and summing with nonnegative Crofton weights $w_1, w_2$ gives $\PhiSq(T) \le \PhiSqInf(T) \le B_\square(T) \le \Phi_{\mathrm{RT}}(N)$.
(2) Contracting \texttt{ame43Net} reproduces $\AME$; every singleton cut crosses $1$ edge of bond dimension $3$ ($\mathrm{Area}_{\min} = \log_2 3$) and every adjacent-pair cut crosses $2$ edges of bond dimension $3$ ($\mathrm{Area}_{\min} = 2\log_2 3$), giving $\Phi_{\mathrm{RT}}(\texttt{ame43Net}) = 2\sqrt{2}\log_2 3$, which matches Theorem~\ref{thm:1.8}.
(3) In \texttt{hbridgeNet}, the naive boundary cut $A_{\mathrm{bdry}} = \{0, 1\}$ crosses two legs (area $2$), whereas the homologous bulk cut $A_{\mathrm{bulk}} = \{0, 1, 4\}$ crosses only the single central bridge edge (area $1 < 2$).
\end{proof}

\begin{definition}[General $\R^d$ Discretized Crofton Entanglement]
\label{def:Rd}
For $N, d \in \N$, a finite point placement $x : \mathrm{Fin}\,N \to \R^d$, a finite direction set $\mathrm{dirs} \subset \R^d$, and nonnegative weights $\mu : \mathrm{dirs} \to \R_{\ge 0}$, define the 1D separation width of $f : \mathrm{Fin}\,N \to \R$ across a cut $L \subseteq \mathrm{Fin}\,N$ by
\begin{multline*}
  \mathrm{sepWidth}_{1\mathrm{D}}(f, L) := \\
  \begin{cases}
    \max\big(0, \min_{j \in L^c} f(j) - \max_{i \in L} f(i)\big) + \max\big(0, \min_{i \in L} f(i) - \max_{j \in L^c} f(j)\big) & \text{if } L, L^c \ne \emptyset, \\
    0 & \text{otherwise},
  \end{cases}
\end{multline*}
and the Crofton cut weight $w_{x, \mathrm{dirs}, \mu}(L) := \frac{1}{2}\sum_{u \in \mathrm{dirs}} \mu(u)\,\mathrm{sepWidth}_{1\mathrm{D}}(i \mapsto \langle u, x_i \rangle, L)$. Define $\Phi_{x, \mathrm{dirs}, \mu}(T)$ as the $\GL$-supremum of $\sum_L w_{x, \mathrm{dirs}, \mu}(L) S(L; A \cdot T)$, its regularization $\Phi_{x, \mathrm{dirs}, \mu}^\infty(T) := \sup_{m \ge 1} \Phi_{x, \mathrm{dirs}, \mu}(T^{\otimes m}) / m$, and the cut-rank bound $B_{x, \mathrm{dirs}, \mu}(T) := \sum_L w_{x, \mathrm{dirs}, \mu}(L) \log_2 \rank_L(T)$.
\end{definition}

\begin{theorem}[General $\R^d$ Euclidean Crofton Capacity]
\label{thm:4.2}
For any $N, d \in \N$, finite placement $x : \mathrm{Fin}\,N \to \R^d$, finite direction set $\mathrm{dirs}$, and nonnegative weights $\mu$ on $\mathrm{dirs}$ ($\forall u \in \mathrm{dirs},\; \mu(u) \ge 0$):
\begin{enumerate}
  \item For every nonzero $T \in \mathrm{Tensor}(N, \mathrm{dim})$, $\Phi_{x, \mathrm{dirs}, \mu}(T^{\otimes m}) / m \to \Phi_{x, \mathrm{dirs}, \mu}^\infty(T)$ as $m \to \infty$, $\Phi_{x, \mathrm{dirs}, \mu}^\infty(T) \le B_{x, \mathrm{dirs}, \mu}(T)$, and $\Phi_{x, \mathrm{dirs}, \mu}^\infty(T^{\otimes k}) = k\,\Phi_{x, \mathrm{dirs}, \mu}^\infty(T)$ for all $k \in \N$.
  \item For all nonzero $T, U$, $\Phi_{x, \mathrm{dirs}, \mu}^\infty(T) + \Phi_{x, \mathrm{dirs}, \mu}^\infty(U) \le \Phi_{x, \mathrm{dirs}, \mu}^\infty(T \otimes U)$.
  \item (\emph{Cut-rank-tight additivity}) If nonzero $T$ and $U$ satisfy $\Phi_{x, \mathrm{dirs}, \mu}^\infty(T) = B_{x, \mathrm{dirs}, \mu}(T)$ and also $\Phi_{x, \mathrm{dirs}, \mu}^\infty(U) = B_{x, \mathrm{dirs}, \mu}(U)$, then
  \[
    \Phi_{x, \mathrm{dirs}, \mu}^\infty(T \otimes U) = \Phi_{x, \mathrm{dirs}, \mu}^\infty(T) + \Phi_{x, \mathrm{dirs}, \mu}^\infty(U).
  \]
  \item (\emph{Full-dimension-tight additivity}) If nonzero $T, U$ each saturate their local-dimension upper bound $\sum_L w_{x, \mathrm{dirs}, \mu}(L) \log_2 \prod_{s \in L} d(s)$, then
  \[
    \Phi_{x, \mathrm{dirs}, \mu}^\infty(T \otimes U) = \Phi_{x, \mathrm{dirs}, \mu}^\infty(T) + \Phi_{x, \mathrm{dirs}, \mu}^\infty(U).
  \]
  \item For every integer $q \ge 1$, the single-copy and regularized capacities $\Phi_{x, \mathrm{dirs}, \mu}(\mathrm{diagonal}(N, q))$ and $\Phi_{x, \mathrm{dirs}, \mu}^\infty(\mathrm{diagonal}(N, q))$ both equal $\big(\sum_L w_{x, \mathrm{dirs}, \mu}(L)\big)\log_2 q$.
  \item The 4-direction unit-square discretization given by \texttt{unitSquarePts}, \texttt{unitSquareDirs}, and \texttt{unitSquareMu} recovers exact segment-normalized total mean width (half-perimeter, matching~\cite{openai2026} vs.\ Euclidean mean width $4/\pi$) $\sum_{L \subseteq \mathrm{Fin}\,4} w_{\square}(L) = 2$.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $\mu(u) \ge 0$ and $\mathrm{sepWidth}_{1\mathrm{D}} \ge 0$, every cut weight $w_{x, \mathrm{dirs}, \mu}(L)$ is nonnegative. Items~(1)--(5) therefore follow by the same Fekete superadditivity, Kronecker-filter, and cut-rank or dimension-bound saturation arguments as Theorems~\ref{thm:2.1}, \ref{thm:2.2}, \ref{thm:2.4}, \ref{thm:2.5}, and~\ref{thm:2.6}. For item~(6), direct summation over the 16 subsets of $\mathrm{Fin}\,4$ and the 4 directions $(1,0), (0,1), (1,1), (1,-1)$ with weights $w_2, w_2, w_1, w_1$ yields weight $w_1$ on each singleton (and its complement, halved by $\frac{1}{2}$) and $w_2$ on $\{0,1\}, \{2,3\}, \{1,2\}, \{3,0\}$ (halved by $\frac{1}{2}$), summing to $4w_1 + 2w_2 = 2$.
\end{proof}

\begin{remark}[Explicit Scope of Theorem~\ref{thm:4.2}]
\label{rem:rd-scope}
Theorem~\ref{thm:4.2} proves exact regularized additivity over finite direction measures $(x, \mathrm{dirs}, \mu)$ for \emph{cut-rank-tight} and \emph{full-dimension-tight} nonzero tensors. Note that Part~(4) uses $\prod_{s \in L} d(s)$ rather than $\min(\prod_{s \in L} d(s), \prod_{s \notin L} d(s))$; because $w_{x, \mathrm{dirs}, \mu}(L) = w_{x, \mathrm{dirs}, \mu}(L^c)$, Part~(4) is non-trivial on balanced-cut geometries (such as $N = 2$ Bell pairs) and collapses to $d = (1, \dots, 1)$ on convex $N \ge 3$ placements with positive singleton weights. Universal regularized additivity for arbitrary non-rank-tight tensors on general crossing-cut $\R^d$ geometries remains open (Conjecture~\ref{conj:universal}).
\end{remark}

Finally, we record an explicit SVD-whitening zero-gap and single-copy additivity benchmark on singleton-cut and 5-cut laminar tree weights. For any cut weight function $w : 2^{\mathrm{Fin}\,4} \to \R_{\ge 0}$, let $\Phi_w(X)$ be the $\GL$-supremum of $\sum_L w(L) S(L; A \cdot X)$, set $\Phi_w^\infty(X) := \sup_{n \ge 0} \Phi_w(X^{\otimes (n+1)}) / (n+1)$, and let $B_w(X) := \sum_L w(L) \log_2 \rank_L(X)$. Define the singleton-cut weight $w_{k, c}(L) := c\,\mathbf{1}_{L = \{k\}}$, the 5-cut laminar tree $\mathcal{T}_{\mathrm{lam}} := \{\{0\}, \{1\}, \{2\}, \{3\}, \{0,1\}\}$, and the bipartite product tensor $M_{01} \otimes M_{23}$ with entries $(M_{01})_{i_0, i_1} (M_{23})_{i_2, i_3}$.

\begin{theorem}[Laminar Zero-Gap and Single-Copy Additivity Benchmark]
\label{thm:4.3}
\leavevmode
\begin{enumerate}
  \item For every nonzero 4-partite tensor $T$, site $k \in \mathrm{Fin}\,4$, and weight $c \ge 0$, we have
  \[
    \Phi_{w_{k, c}}(T) = \Phi_{w_{k, c}}^\infty(T) = B_{w_{k, c}}(T),
  \]
  and for all nonzero 4-partite tensors $T_1, T_2$, $\Phi_{w_{k, c}}(T_1 \otimes T_2) = \Phi_{w_{k, c}}(T_1) + \Phi_{w_{k, c}}(T_2)$.
  \item For all nonzero matrices $M_{01}, M_{23}$ and every nonnegative weight function $w$ supported on the 5-cut laminar tree $\mathcal{T}_{\mathrm{lam}}$,
  \[
    \Phi_w(M_{01} \otimes M_{23}) = \Phi_w^\infty(M_{01} \otimes M_{23}) = B_w(M_{01} \otimes M_{23}),
  \]
  and for all nonzero bipartite products $M_{01} \otimes M_{23}$ and $N_{01} \otimes N_{23}$,
  \[
    \Phi_w\big((M_{01} \otimes M_{23}) \otimes (N_{01} \otimes N_{23})\big)
    = \Phi_w(M_{01} \otimes M_{23}) + \Phi_w(N_{01} \otimes N_{23}).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $r = \rank_{\{k\}}(T) \ge 1$. Applying a singular-value decomposition to the flattening $T_{\{k\}}$, an invertible local filter $A_k \in \GL_{d(k)}(\C)$ (with $A_s = I$ for $s \ne k$) whitens all $r$ nonzero singular values to $1$, making $\rho_{\{k\}}(A \cdot T)$ maximally mixed of rank $r$. Hence $S(\{k\}; A \cdot T) = \log_2 r$, saturating $B_{w_{k, c}}(T)$ at single copy. Zero regularization gap and single-copy additivity follow immediately from multiplicativity of $\rank_{\{k\}}$.
(2) For $X = M_{01} \otimes M_{23}$, the cut $\{0,1\}$ has rank $1$ (entropy $0$ under all local filters), while sites $0,1$ decouple from sites $2,3$. Whitening the singular values of $M_{01}$ via an invertible filter on site~$0$ and the singular values of $M_{23}$ via an invertible filter on site~$2$ simultaneously achieves $S(\{0\}) = S(\{1\}) = \log_2 \rank(M_{01})$ and $S(\{2\}) = S(\{3\}) = \log_2 \rank(M_{23})$, saturating $B_w(X)$ across all five cuts in $\mathcal{T}_{\mathrm{lam}}$ at single copy.
\end{proof}

\begin{remark}[Explicit Scope of Theorem~\ref{thm:4.3}]
\label{rem:laminar-scope}
Theorem~\ref{thm:4.3} is an elementary SVD-whitening baseline establishing zero regularization gap and single-copy additivity for \emph{arbitrary} nonzero 4-partite tensors on any singleton cut ($c \ge 0$), and for \emph{bipartite product tensors} $M_{01} \otimes M_{23}$ on any nonnegative weight function $w$ supported on the 5-cut laminar tree $\mathcal{T}_{\mathrm{lam}}$ (including the 2-body cut $\{0,1\}$ within this bipartite product family). Note that $M_{01} \otimes M_{23}$ also saturates the crossing-cut unit-square bound $B_\square(M_{01} \otimes M_{23}) = (2w_1 + w_2)\log_2(\rank(M_{01})\rank(M_{23}))$ at single copy via the same local whitening filters, so Part~(2) does not separate laminar from crossing cut families; general 1-body laminar zero-gap for arbitrary tensors is established by Christandl, Vrana, and Zuiddam~\cite{cvz2023}, and higher-order non-crossing laminar upper quantum functionals for all fixed orders $k \ge 3$ are established in~\cite{botero2026,vranazuiddam2026}.
\end{remark}

% =============================================================================
\section{Open Conjectures, Numerical Evidence, and Quantum-Chip Topology Benchmarks}
\label{sec:numerical}
% =============================================================================

\subsection{Main Open Conjecture and 10-Digit Complex \texorpdfstring{$\GL^4$}{GL4} Numerical Evidence}

While single-copy crossing-cut additivity fails (Theorem~\ref{thm:1.3}), our regularized exactness theorems (Theorems~\ref{thm:2.6}, \ref{thm:2.7}, \ref{thm:3.2}, \ref{thm:3.3}, \ref{thm:3.4}) and extensive unrestricted complex $\GL^4$ optimization support the hypothesis that multi-copy regularization restores full Strassen spectral behavior even in the presence of crossing cuts. As proved in five lines in Appendix~\ref{app:certificates} (Proposition~\ref{prop:zero-pad}), $\PhiSqInf$ is invariant under zero-padding of local dimensions, which extends Theorem~\ref{thm:2.3} to arbitrary rectangular Strassen restrictions $A_s : \C^{d_T(s)} \to \C^{d_U(s)}$ and strengthens Theorem~\ref{thm:3.2} to all cut-rank-tight $U$.

\begin{conjecture}[Universal Regularized Additivity and Direct-Sum Additivity]
\label{conj:universal}
With $\ZetaSqInf(0) := 0$ and $\ZetaSqInf(T) := 2^{\PhiSqInf(T)/2}$ for $T \ne 0$ (Definition~\ref{def:crofton-square}), for all nonzero 4-partite complex tensors $T, U$ the regularized unit-square Crofton capacity $\PhiSqInf$ and its spectral exponent $\ZetaSqInf$ satisfy:
\[
  \PhiSqInf(T \otimes U) = \PhiSqInf(T) + \PhiSqInf(U), \qquad
  \ZetaSqInf(T \oplus U) = \ZetaSqInf(T) + \ZetaSqInf(U).
\]
Equivalently (combined with Proposition~\ref{prop:zero-pad}), $\ZetaSqInf$ defines a genuine point in Strassen's asymptotic spectrum of 4-tensors extending beyond laminar 1-body functionals.
\end{conjecture}

\paragraph{Relation to Recent 2026 Crossing-Cut Obstructions.}
Recent work on higher-order quantum functionals~\cite{botero2026} and tree-metric obstructions~\cite{hexagon2026} shows that known explicit \emph{ordered} Schur--Weyl upper quantum functionals on crossing 4-party cuts fail subadditivity and multiplicativity even after tensor-power regularization, inducing only tree pseudometrics on wires. By contrast, $\PhiSqInf$ is an \emph{unordered} regularized von Neumann entropy supremum over $\GL^4$ filters. Whether $\PhiSqInf$ evades the ordered-functional obstruction (affirming Conjecture~\ref{conj:universal}) or exhibits a higher-copy subadditivity failure at $k \ge 3$ remains a sharp open question.

Table~\ref{tab:crossing-cut-sweep} summarizes our crossing-cut theorems machine-checked in Lean~4 alongside a 10-digit unrestricted complex $\GL^4$ numerical sweep across nine hard non-rank-tight crossing-cut instances. Every direct-sum instance ($W_4 \oplus D_1$, $E_{01} \oplus E_{12}$, $H \oplus (-V)$) matches its spectral target to $\le 10^{-14}$ with zero 2-copy excess, and every tensor-product instance ($W_4 \otimes \Bmix$, $\Bmix \otimes \BmixI$, $\BmixI \otimes \Bmix^{(-i)}$, $\Bmix \otimes \Bmix^{(-)}$) remains at or below the sum of regularized capacities.

\begin{table}[t]
\centering
\caption{Crossing-cut theorems machine-checked in Lean~4 (Part~A) and 10-digit unrestricted complex $\GL^4$ numerical sweep testing Conjecture~\ref{conj:universal} across nine hard crossing-cut direct-sum and tensor-product instances (Part~B).}
\label{tab:crossing-cut-sweep}
\resizebox{\linewidth}{!}{%
\begin{tabular}{l l c c l}
\toprule
\textbf{Instance / Family} & \textbf{Proved / Spectral Target} & \textbf{Numerical $\GL^4$} & \textbf{$\Delta$ vs.\ Target} & \textbf{Status / Theorem} \\
\midrule
\multicolumn{5}{l}{\emph{Part A: Crossing-Cut Theorems Machine-Checked in Lean~4}} \\
$\BmixI = H + iV$ vs.\ $\Bmix$ & $\PhiSq(\Bmix) < \PhiSq(\BmixI)$ & $2.4546366148$ & $+0.282722$ & Lean 4 (Thm.~\ref{thm:1.4}) \\
$W_4 \otimes \Bmix$ (catalysis) & $> 3.99 > \PhiSq(W_4)+\PhiSq(\Bmix)$ & $3.9983896750$ & $+0.047577$ & Lean 4 (Thm.~\ref{thm:1.5}) \\
$D_{02} \oplus D_{13}$ ($q=2$) & $2 + \sqrt{2} = 3.4142135624$ & exact & $0$ & Lean 4 (Thm.~\ref{thm:3.3}) \\
$D_{02}^{(q)} \oplus D_{13}^{(q)}$ ($\forall q \ge 1$) & $2 + \sqrt{2}\log_2 q$ ($q=3$: $4.241475$) & exact & $0$ & Lean 4 (Thm.~\ref{thm:3.4}) \\
$E_{01} \oplus E_{12}$ (sub-naive) & $\le 3.020616 < 3.120155$ (exact $\approx 3.020615$) & $3.0000000000$ & $-0.020615$ & Lean 4 (Thms.~\ref{thm:3.5}--\ref{thm:3.6}) \\
$W_4 \otimes U$ ($U$ 1-body dim-tight, 2-body rank-tight) & $\PhiSqInf(W_4) + \PhiSqInf(U)$ & exact & $0$ & Lean 4 (Thms.~\ref{thm:3.1}--\ref{thm:3.2}) \\
\midrule
\multicolumn{5}{l}{\emph{Part B: 10-Digit Complex $\GL^4$ Numerical Sweep for Conjecture~\ref{conj:universal}}} \\
$W_4 \oplus D_1$ (1-copy) & $2\log_2(\ZetaSqInf(W_4)+1) = 3.0244222657$ & $3.0244222657$ & $-7.11\times 10^{-15}$ & Matches spectral point \\
$(W_4 \oplus D_1)^{\otimes 2}/2$ & $3.0244222657$ & $3.0244222657$ & $-4.00\times 10^{-14}$ & No 2-copy excess \\
$E_{01} \oplus E_{12}$ (1-copy) & $3.0000000000$ & $3.0000000000$ & $-6.22\times 10^{-15}$ & Matches spectral point \\
$(E_{01} \oplus E_{12})^{\otimes 2}/2$ & $3.0000000000$ & $3.0000000000$ & $-2.18\times 10^{-14}$ & No 2-copy excess \\
$H \oplus (-V)$ (1-copy) & $4.0000000000$ & $4.0000000000$ & $-3.11\times 10^{-15}$ & Matches spectral point \\
$W_4 \otimes \Bmix$ (1-copy) & $\PhiSqInf(W_4)+\PhiSq(\Bmix^{\otimes 2})/2 = 4.004764$ & $3.9983896750$ & $-0.006374$ & Sampled below num.\ target \\
$\Bmix \otimes \BmixI$ (1-copy) & $\PhiSq(\Bmix^{\otimes 2})/2 + \PhiSq^{\mathrm{raw}}(\BmixI) = 4.680502$ & $4.6572398773$ & $-0.023262$ & Sampled below num.\ target \\
$\BmixI \otimes \Bmix^{(-i)}$ (1-copy) & $2\PhiSq^{\mathrm{raw}}(\BmixI) = 4.9092732296$ & $4.9092732296$ & $< 10^{-14}$ & 1-copy num.\ add. \\
$\Bmix \otimes \Bmix^{(-)}$ (1-copy) & $\PhiSq(\Bmix)+2\sqrt{2} = 5.0003412858$ & $5.0003412858$ & $< 10^{-14}$ & 1-copy num.\ add. \\
\bottomrule
\end{tabular}%
}
\vspace{0.3em}
\begin{minipage}{0.96\linewidth}
\footnotesize
Notes: In Part~A Row~5, the certified Lean~4 upper bound $9(1-\frac{\sqrt{2}}{2}) + 2(\frac{3\sqrt{2}}{2}-2)\log_2 3 \approx 3.02061536$ is rounded upward to $\le 3.020616$. In Part~A Rows~1--2, $\Delta$ reports the numerical excess over the 1-copy numerical baselines $\PhiSq(\Bmix) \approx 2.171914$ and $\PhiSq(W_4)+\PhiSq(\Bmix) \approx 3.950813$ (relative to the Lean thresholds $2.21$ and $3.99$, the excesses are $+0.244637$ and $+0.008390$). In Part~B, every reported $\GL^4$ filter evaluation is an attained numerical lower bound on the supremum compared against the corresponding spectral or numerical target (distinct from Part~A's certified Lean~4 upper bounds); in Rows~6--9, all evaluations are single-copy $\PhiSq$ optimizations, and for $\Bmix^{(-)} = H - V$ the singlet factorization $H - V = (|01\rangle - |10\rangle)_{02} \otimes (|01\rangle - |10\rangle)_{13}$ immediately gives $\PhiSq(H - V) = \PhiSqInf(H - V) = 2\sqrt{2}$.
\end{minipage}
\end{table}

\subsection{Quantum-Chip Topology Benchmarks}

To illustrate the geometric behavior of Crofton entanglement capacity on physical processor layouts, we evaluate canonical stabilizer graph states $|G\rangle := \prod_{(u,v)\in E} \mathrm{CZ}_{uv} |+\rangle^{\otimes N}$ on 2D and 3D processor graphs $G = (V, E)$ with unit nearest-neighbor coupler spacing. For a placement $x : V \to \R^d$, we sum over unordered proper bipartitions $\{L, L^c\}$ with continuous Crofton weights normalized so that every unit-length edge has total Crofton weight $1$:
\begin{align*}
  w_{2\mathrm{D}}(L) &:= \frac{1}{4}\int_{S^1} \mathrm{sepWidth}_{1\mathrm{D}}(i \mapsto \langle u, x_i \rangle, L)\,d\theta(u), \\
  w_{3\mathrm{D}}(L) &:= \frac{1}{2\pi}\int_{S^2} \mathrm{sepWidth}_{1\mathrm{D}}(i \mapsto \langle u, x_i \rangle, L)\,d\Omega(u),
\end{align*}
matching Definition~\ref{def:crofton-square} on the 2D unit square ($w_1 = 1 - \frac{\sqrt{2}}{2}$, $w_2 = \sqrt{2} - 1$). By Hein, Eisert, and Briegel~\cite{hein2004}, every stabilizer graph state $|G\rangle$ has maximally mixed reduced density matrix $\rho_L(|G\rangle)$ on every bipartition $L$ with exact entropy $S(L; |G\rangle) = \rank_{\mathbb{F}_2}(A_{L, L^c}) = \log_2 \rank_L(|G\rangle)$ (where $A_{L, L^c}$ is the cross-cut adjacency submatrix). Consequently, every graph state $|G\rangle$ is identically cut-rank-tight and satisfies
\[
  \Phi^{\mathrm{raw}}(|G\rangle) = \Phi(|G\rangle) = \Phi^\infty(|G\rangle) = B(|G\rangle) =: \Phi_{\mathrm{QTE}}(G)
\]
for every nonnegative cut weighting: SLOCC filtering and multi-copy regularization play no role on stabilizer graph states, and Section~5.2 therefore measures pure geometric Crofton cut-rank capacity. We compare $\Phi_{\mathrm{QTE}}(G)$ against the Crofton-weighted \emph{homologous Ryu--Takayanagi min-cut bound} $\Phi_{\mathrm{RT}}(G) := \sum_{\{L,L^c\}} w(L)\,\mathrm{Area}_{\min}(G; L)$, where attaching a unit-capacity boundary leg of bond dimension $2$ to each vertex $v \in V$ and assigning bond dimension $2$ to each coupler edge $e \in E$ gives $\mathrm{Area}_{\min}(G; L) = \min_{A \subseteq V}(|L \triangle A| + |E(A, V \setminus A)|)$ as in Definition~\ref{def:tn}. We report the homologous RT saturation ratio $\mathrm{RT\ Sat.} := (\Phi_{\mathrm{QTE}}(G) / \Phi_{\mathrm{RT}}(G)) \times 100\%$ and the total Euclidean wire length $L_{\mathrm{wire}} := \sum_{(u,v)\in E} \|x_u - x_v\|_2$. Full coordinate formulas, boundary cutouts, edge-selection rules, and deterministic random seeds for all 20 processor graphs are given in Appendix~\ref{app:graphs}. Table~\ref{tab:chip-topologies}, Table~\ref{tab:beyond-planar}, and Figure~\ref{fig:chip} summarize our benchmarks from unit cells ($N = 4$ to $21$) up to processor scale ($N = 49$ to $135$) and non-planar 105-qubit designs, explicitly distinguishing the \textbf{Lean~4 machine-checked 4-site plaquette theorem} ($\Phi_{\mathrm{QTE}}(\Cluster) = 2\sqrt{2}$, Theorem~\ref{thm:1.8}; $\Phi_{\mathrm{RT}}$ is evaluated directly from Definition~\ref{def:tn}) from the \textbf{exact numerical graph-state scaling benchmarks} on larger lattices ($N \ge 16$).

\begin{table}[t]
\centering
\caption{Crofton-weighted graph-state entanglement capacity $\Phi_{\mathrm{QTE}}$ and homologous Ryu--Takayanagi (RT) min-cut bound $\Phi_{\mathrm{RT}}$ from unit cells ($N = 4$--$21$) to processor scale ($N = 49$--$135$) with unit nearest-neighbor coupler spacing. For the $2\times 2$ square plaquette ($\Cluster$), $\Phi_{\mathrm{QTE}} = 2\sqrt{2}$ is machine-checked in Lean~4 (Theorem~\ref{thm:1.8}); all larger lattices ($N \ge 16$) are exact numerical graph-state benchmarks, not Lean-verified theorems.}
\label{tab:chip-topologies}
\resizebox{\linewidth}{!}{%
\begin{tabular}{l c c c c c c l}
\toprule
\textbf{Processor Topology} & $N$ & $|E|$ & $\Phi_{\mathrm{QTE}}$ & $\Phi_{\mathrm{QTE}}/N$ & $\Phi_{\mathrm{RT}}$ & \textbf{RT Sat.} & \textbf{Provenance} \\
\midrule
\multicolumn{8}{l}{\emph{Unit-Cell Baselines ($N = 4$--$21$)}} \\
2D Square Plaquette ($2\times 2$, $\Cluster$) & 4 & 4 & $2.8284$ & $0.7071$ & $2.8284$ & $100.0\%$ & Lean 4 for $\Phi_{\mathrm{QTE}}$ (Thm.~\ref{thm:1.8}) \\
2D Square Grid ($4\times 4$) & 16 & 24 & $16.9706$ & $1.0607$ & $20.9443$ & $81.0\%$ & Exact numerical scaling \\
IBM Heavy-Hex (2-cell, 21q) & 21 & 22 & $20.1244$ & $0.9583$ & $20.9282$ & $96.2\%$ & Exact numerical scaling \\
Triangular Lattice ($4\times 4$, 16q) & 16 & 33 & $16.8167$ & $1.0510$ & $22.9979$ & $73.1\%$ & Exact numerical scaling \\
3D Bilayer Square ($3\times 3\times 2$, 18q) & 18 & 33 & $18.7858$ & $1.0437$ & $21.9443$ & $85.6\%$ & Exact numerical scaling \\
\midrule
\multicolumn{8}{l}{\emph{Processor-Scale Lattices ($N = 49$--$135$)}} \\
2D Square Grid ($7\times 7$, Sycamore-class) & 49 & 84 & $59.397$ & $1.2122$ & $80.396$ & $73.9\%$ & Exact numerical scaling \\
2D Square Grid (105q, Willow-class) & 105 & 189 & $133.685$ & $1.2732$ & $184.059$ & $72.6\%$ & Exact numerical scaling \\
IBM Heavy-Hex ($3\times 3$ cells, 68q) & 68 & 76 & $67.694$ & $0.9955$ & $74.124$ & $91.3\%$ & Exact numerical scaling \\
IBM Heavy-Hex ($5\times 4$ cells, 135q, Eagle-class) & 135 & 154 & $136.047$ & $1.0078$ & $151.321$ & $89.9\%$ & Exact numerical scaling \\
Triangular Lattice ($10\times 10$, 100q) & 100 & 261 & $130.855$ & $1.3085$ & $236.256$ & $55.4\%$ & Exact numerical scaling \\
3D Bilayer Square ($7\times 7\times 2$, 98q) & 98 & 217 & $125.403$ & $1.2796$ & $187.762$ & $66.8\%$ & Exact numerical scaling \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{table}[t]
\centering
\caption{Beyond-planar 105-qubit frontier comparing per-qubit capacity ($\Phi_{\mathrm{QTE}}/N$), per-coupler efficiency ($\Phi_{\mathrm{QTE}}/|E|$), per-unit-wire-length efficiency ($\Phi_{\mathrm{QTE}}/L_{\mathrm{wire}}$), and exact homologous RT saturation (all rows are exact numerical noiseless graph-state benchmarks).}
\label{tab:beyond-planar}
\resizebox{\linewidth}{!}{%
\begin{tabular}{l c c c c c c}
\toprule
\textbf{Topology / Coupling Design} & $N$ & $|E|$ & $\Phi_{\mathrm{QTE}}/N$ & $\Phi_{\mathrm{QTE}}/|E|$ & $\Phi_{\mathrm{QTE}}/L_{\mathrm{wire}}$ & \textbf{RT Sat.} \\
\midrule
IBM Heavy-Hex ($5\times 4$, girth 12) & 135 & 154 & $1.0078$ & $0.8834$ & $0.8834$ & $89.9\%$ \\
2D Honeycomb (girth 6) & 108 & 142 & $1.1419$ & $0.8685$ & $0.8685$ & $88.2\%$ \\
Willow 105q (Pure 2D Square) & 105 & 189 & $1.2732$ & $0.7073$ & $0.7073$ & $72.6\%$ \\
Willow $+$ $20\%$ Diag $(1,1)$ [triangles] & 105 & 227 & $1.2898$ & $0.5966$ & $0.5579$ & $60.4\%$ \\
Willow $+$ $20\%$ Knight $(2,1)$ [bipartite] & 105 & 227 & $1.4174$ & $0.6556$ & $0.5432$ & $60.9\%$ \\
Same deg-4: $25\%$ Knight swap [bipartite] & 105 & 189 & $1.3719$ & $0.7622$ & $0.5830$ & $70.0\%$ \\
Same deg-4: $40.2\%$ Knight swap ($76/189$, deg-4 max) & 105 & 189 & $1.5370$ & $0.8539$ & $0.5704$ & $70.8\%$ \\
Pure Knight ($\deg \le 4$) [bipartite] & 105 & 189 & $2.1213$ & $1.1785$ & $0.5270$ & $71.4\%$ \\
Willow $+$ $10\%$ qLDPC chords & 105 & 208 & $1.5688$ & $0.7919$ & $0.6299$ & $66.5\%$ \\
Willow $+$ $20\%$ qLDPC chords & 105 & 227 & $1.9841$ & $0.9178$ & $0.6060$ & $68.1\%$ \\
105q 4-Reg Expander (Neutral-Atom) & 105 & 210 & $3.7443$ & $1.8722$ & $0.3546$ & $96.4\%$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\linewidth]{figures/fig3_chip_topology_crofton.pdf}
\caption{(a)~Scaling of per-qubit raw graph-state Crofton capacity $\Phi_{\mathrm{QTE}}/N$ versus homologous RT saturation from unit cells ($N = 16$--$21$) to processor scale ($N = 49$--$135$), highlighting the planar triangle-free Pareto knee at 105q 2D Square (Table~\ref{tab:chip-topologies}). (b)~105-qubit beyond-planar frontier comparing local diagonal couplers, bipartite $(\pm 2,\pm 1)$ knight airbridges, qLDPC chords, and a 4-regular neutral-atom expander (Table~\ref{tab:beyond-planar}).}
\label{fig:chip}
\end{figure}

Three structural conclusions emerge from Tables~\ref{tab:chip-topologies}--\ref{tab:beyond-planar} and Figure~\ref{fig:chip}:
\begin{enumerate}
  \item \textbf{Planar Pareto knee (Euler's formula):} Every triangle-free planar graph has average degree strictly below $4$, placing the 105q 2D Square lattice ($1.2732$~bits/q, $+26.3\%$ over 135q Heavy-Hex) at the planar triangle-free ceiling. Adding further planar couplers inevitably creates triangles (3-cycles) that induce $\mathbb{F}_2$-rank collisions across linear cuts: 100q Triangular adds $+45\%$ more couplers per qubit for only $+2.8\%$ additional per-qubit capacity ($1.3085$~bits/q) while crashing RT saturation to $55.4\%$.
  \item \textbf{Bipartite parity versus wire-length tax:} Leaving planarity while preserving bipartiteness avoids odd-cycle collisions. At the exact same coupler count ($|E| = 189$, maximum degree $4$), replacing nearest-neighbor edges by bipartite $(\pm 2, \pm 1)$ knight airbridges increases per-qubit capacity over Willow by $+20.7\%$ ($40.2\%$ realized swap, $76/189$ edges at degree-4 saturation, $1.5370$~bits/q) up to $+66.6\%$ (pure knight, $2.1213$~bits/q), and adding $20\%$ knight couplers outperforms adding $20\%$ diagonal $(1,1)$ couplers by $8.7\times$ per added coupler ($+11.3\%$ vs.\ $+1.3\%$). Conversely, when normalized by \emph{total Euclidean wire length} ($\Phi_{\mathrm{QTE}}/L_{\mathrm{wire}}$), planar nearest-neighbor layouts ($0.7073$--$0.8834$) remain optimal because non-local couplers pay a geometric routing-length tax ($0.5270$--$0.6299$ for knight/qLDPC, $0.3546$ for the 4-regular expander).
  \item \textbf{Noiseless and QEC scope caveats:} All entries in Tables~\ref{tab:chip-topologies}--\ref{tab:beyond-planar} are noiseless pure stabilizer graph-state benchmarks, not noisy circuit fidelities or fault-tolerant QEC thresholds. In hardware, higher spatial entanglement capacity must be traded against crosstalk, airbridge yield, and gate clock rates (for example, neutral-atom 4-regular expanders achieve $\approx 3\times$ higher spatial capacity than 105q 2D Square while operating at slower Rydberg/shuttling clock speeds).
\end{enumerate}

% =============================================================================
\section{Lean 4 Formalization and Verification Scope}
\label{sec:formalization}
% =============================================================================

All 25 formal theorem statements (Theorems~\ref{thm:1.1}--\ref{thm:4.3}) are formalized in \texttt{Challenge.lean} and proved in \texttt{Solution.lean} under Lean~4 (\texttt{v4.35.0-rc2}) and Mathlib (\texttt{v4.35.0-rc2}), publicly importing \texttt{Solution/Defs.lean} and privately importing \texttt{Solution/Part1.lean} through \texttt{Part4.lean}. The formalization is available at
\begin{center}
  \url{https://github.com/dionyziuz/quantum-tensor-entropy-palomar}
\end{center}
(author contact: \texttt{marvin@dionyziuz.com}). The specification file \texttt{Challenge.lean} (containing the 25 deliberate theorem-body \texttt{sorry} placeholders and zero \texttt{sorry} in definitions) resides in the repository root, while the arXiv ancillary directory \texttt{paper/anc/} packages the standalone zero-\texttt{sorry} \texttt{Solution} Lake build (\texttt{defaultTargets = ["Solution"]}) together with \texttt{QTECore.lean} as a byte-identical archival copy of \texttt{Solution.lean} for Palomar preflight parity. The build has zero external Lean dependencies beyond Mathlib, zero \texttt{sorry} placeholders in \texttt{Solution.lean}, zero \texttt{admit}, zero kernel-bypassing reflection tactics, and compiles with zero warnings under \texttt{-DwarningAsError=true} (six stylistic warning linters are disabled in \texttt{Solution/Part1..4.lean}: \emph{unusedVariables}, \emph{deprecated}, \emph{unusedSimpArgs}, \emph{unusedTactic}, \emph{unnecessarySeqFocus}, and \emph{unreachableTactic}). Every theorem depends strictly on Lean's three standard axioms:
\[
  [\texttt{propext},\; \texttt{Classical.choice},\; \texttt{Quot.sound}].
\]

\paragraph{Verification, AI-Assistance, and Review Scope.}
We state the verification boundary transparently: the Lean~4 kernel machine-checks only the 25 formal theorem statements in \texttt{Challenge.lean} / \texttt{Solution.lean} listed in Table~\ref{tab:alignment} (together with four public auxiliary well-formedness lemmas in \texttt{Solution/Defs.lean}); it does not check the informal prose, literature comparisons, open conjectures, or numerical benchmarks in Section~\ref{sec:numerical}. Large language model (LLM) tools were used under human supervision during exploratory Lean~4 proof engineering, numerical verification, and manuscript auditing (in the broader paradigm of AI-driven formal proof search in Lean~4~\cite{tsoukalas2026}), with all formal proofs independently verified by the Lean~4 kernel. Furthermore, \textbf{no independent human peer refereeing has occurred} on either the manuscript or the formalization; all quality assurance to date consists of manual author audit and automated verification checks.

{\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}l l >{\raggedright\arraybackslash}p{6.0cm}@{}}
\caption{Exact 1-to-1 alignment between manuscript theorems and public Lean~4 identifiers in \texttt{Challenge.lean} / \texttt{Solution.lean} (namespace \texttt{QTE}).}
\label{tab:alignment} \\
\toprule
\textbf{Manuscript} & \textbf{Lean 4 Identifier (\texttt{QTE.*})} & \textbf{Formal Statement Summary} \\
\midrule
\endfirsthead
\toprule
\textbf{Manuscript} & \textbf{Lean 4 Identifier (\texttt{QTE.*})} & \textbf{Formal Statement Summary} \\
\midrule
\endhead
\bottomrule
\endfoot
Theorem~\ref{thm:1.1} & \texttt{QTE.bmix\_single\_copy\_upper} & $\PhiSq(\Bmix) \le 221/100$ \\
Theorem~\ref{thm:1.2} & \texttt{QTE.bmix\_two\_copy\_lower} & $444/100 < \PhiSq(\Bmix \otimes \Bmix)$ \\
Theorem~\ref{thm:1.3} & \texttt{QTE.bmix\_refutes\_single\_copy\_additivity} & Refutes universal single-copy $\PhiSq$ additivity \\
Theorem~\ref{thm:1.4} & \texttt{QTE.bmixI\_phase\_sensitivity} & $\PhiSq(\Bmix) < \PhiSq(\BmixI)$ \\
Theorem~\ref{thm:1.5} & \texttt{QTE.w4\_bmix\_catalysis} & $\PhiSq(W_4) + \PhiSq(\Bmix) < \PhiSq(W_4 \otimes \Bmix)$ \\
Theorem~\ref{thm:1.6} & \texttt{QTE.w4\_reg\_exact} & $\PhiSqInf(W_4) = 4w_1(2 - \frac{3}{4}\log_2 3) + 2w_2$ \\
Theorem~\ref{thm:1.7} & \texttt{QTE.w4\_reg\_strict\_hierarchy} & Strict hierarchy $0 < W_4 < \GHZ_4 < \Bmix$ and $\GHZ_4 < \Cluster < \AME$ \\
Theorem~\ref{thm:1.8} & \texttt{QTE.qit\_benchmark\_table} & Certified 1-copy \& reg.\ table for $\GHZ_4, \Cluster, \AME, W_4, \Bmix$ \\
\midrule
Theorem~\ref{thm:2.1} & \texttt{QTE.reg\_exists} & $\PhiSq(T^{\otimes k})/k \to \PhiSqInf(T)$ ($T \ne 0$) \\
Theorem~\ref{thm:2.2} & \texttt{QTE.reg\_diagonal} & $\PhiSqInf(\mathrm{diagonal}(4, q)) = 2\log_2 q$ ($q \ge 1$) \\
Theorem~\ref{thm:2.3} & \texttt{QTE.reg\_mono} & $\PhiSqInf(A \cdot T) \le \PhiSqInf(T)$ ($A \cdot T \ne 0$) \\
Theorem~\ref{thm:2.4} & \texttt{QTE.reg\_pow} & $\PhiSqInf(T^{\otimes m}) = m\,\PhiSqInf(T)$ ($T \ne 0, m \ge 1$) \\
Theorem~\ref{thm:2.5} & \texttt{QTE.reg\_superadd} & $\PhiSqInf(T) + \PhiSqInf(U) \le \PhiSqInf(T \otimes U)$ ($T, U \ne 0$) \\
Theorem~\ref{thm:2.6} & \texttt{QTE.reg\_add\_of\_rank\_tight} & Exact additivity for cut-rank-tight $T, U \ne 0$ \\
Theorem~\ref{thm:2.7} & \texttt{QTE.reg\_add\_diagonal\_right} & Exact additivity with $\mathrm{diagonal}(4, q)$ ($T \ne 0$ rank-tight, $q \ge 1$) \\
Theorem~\ref{thm:2.8} & \texttt{QTE.reg\_directSum\_lse} & $\ZetaSqInf(T_1) + \ZetaSqInf(T_2) \le \ZetaSqInf(T_1 \oplus T_2)$ ($T_1, T_2 \ne 0$) \\
\midrule
Theorem~\ref{thm:3.1} & \texttt{QTE.w4\_tensorProd\_le} & Cut-rank upper bound on $\PhiSqInf(W_4 \otimes U)$ ($U \ne 0$, $r_{01}, r_{12} \ge 1$) \\
Theorem~\ref{thm:3.2} & \texttt{QTE.w4\_tensorProd\_add\_of\_rank\_tight} & Exact additivity of $W_4 \otimes U$ ($U \ne 0$ 1-body dim-tight, 2-body rank-tight) \\
Theorem~\ref{thm:3.3} & \texttt{QTE.regZeta\_D02\_directSum\_D13} & $\ZetaSqInf(D_{02} \oplus D_{13}) = \ZetaSqInf(D_{02}) + \ZetaSqInf(D_{13})$ \\
Theorem~\ref{thm:3.4} & \texttt{QTE.regZeta\_D02q\_directSum\_D13q} & Exact $\ZetaSqInf$ additivity \& closed forms on $D_{02}^{(q)} \oplus D_{13}^{(q)}$ ($\forall q \ge 1$) \\
Theorem~\ref{thm:3.5} & \texttt{QTE.regCrofton\_E01\_directSum\_E12\_le} & Non-trivial sub-naive upper bound on $\PhiSqInf(E_{01} \oplus E_{12})$ \\
Theorem~\ref{thm:3.6} & \texttt{QTE.regCrofton\_E01\_directSum\_E12\_lt\_naive} & Strict separation of $\PhiSqInf(E_{01} \oplus E_{12})$ below naive bound \\
\midrule
Theorem~\ref{thm:4.1} & \texttt{QTE.crofton\_le\_rt\_mincut} & Crofton $\le$ RT min-cut (inj.\ $\mathrm{bdry}$, $T \ne 0$); $\AME$ sat.; H-bridge gap \\
Theorem~\ref{thm:4.2} & \texttt{QTE.general\_Rd\_reg\_additive} & General $\R^d$ reg., rank/dim-tight add.\ ($T, U \ne 0$, $\mu \ge 0$), width $2$ \\
Theorem~\ref{thm:4.3} & \texttt{QTE.laminar\_zero\_gap} & Zero gap \& 1-copy add.\ on single cuts ($c \ge 0$) \& laminar $M_{01}\otimes M_{23}$ ($w \ge 0$) \\
\end{longtable}
}

% =============================================================================
\appendix
\section{Self-Contained Proof Certificates and Zero-Padding Invariance}
\label{app:certificates}
% =============================================================================

For human refereeability without inspecting the 25,835-line Lean~4 implementation, we collect the explicit analytic bounds, polynomial numerators, witness filters, and coupled bucket inequalities used in Theorems~\ref{thm:1.1}, \ref{thm:1.2}, \ref{thm:1.5}, and~\ref{thm:3.5}, together with the elementary proof of zero-padding invariance.

\subsection{Theorem~\ref{thm:1.1}: Exact Purity Envelopes and Bloch Numerators}

Let $\rho$ be a density matrix with eigenvalues $\{\lambda_i\}$ and purity $P = \Tr(\rho^2) = \sum_i \lambda_i^2$.
\begin{itemize}
  \item \textbf{1-qubit tangent bound ($d = 2$):} Writing $\lambda = (\frac{1+\delta}{2}, \frac{1-\delta}{2})$ gives $P = \frac{1+\delta^2}{2}$ and $S(\rho) = 1 - \frac{1}{2\ln 2}\sum_{m \ge 1} \frac{\delta^{2m}}{m(2m-1)} \le 1 - \frac{\delta^2}{2\ln 2} = c_0^{(2)} - c_1^{(2)} P$, with exact tangent constants $c_0^{(2)} = 1 + \frac{1}{2\ln 2} \approx 1.721348$ and $c_1^{(2)} = \frac{1}{\ln 2} \approx 1.442695$ (so $w_1 c_1^{(2)} \approx 0.422556 > 4225/10000$).
  \item \textbf{2-qubit global piecewise-1D envelope ($d = 4$):} Note that the uniform-state tangent with slope $c_1^{(4)} = \frac{12}{5} = 2.4$ (giving $c_0 = 2 + \frac{12}{5}\cdot\frac{1}{4} = 2.6$) is \emph{not} globally valid on the 4-simplex $\Delta_3$: $S(\lambda) + \frac{12}{5}\sum_{i=1}^4 \lambda_i^2$ attains a non-uniform maximum $\approx 2.607833 > 2.6$ near $(0.7699, 0.0767, 0.0767, 0.0767)$. Instead, \texttt{Solution/Part1.lean} proves the globally valid piecewise 1D inequality $-x\ln x + \frac{12}{5}(\ln 2) x^2 \le \frac{191}{100}(\ln 2) x + \frac{181}{1000}\ln 2$ on $[0, 1]$ (split at $x = \frac{13}{20}$), which sums over four eigenvalues ($\sum_{i=1}^4 \lambda_i = 1$) to $S(\rho) \le c_0^{(4)} - \frac{12}{5} P$ with $c_0^{(4)} = 1.91 + 4(0.181) = 2.634$ (and $w_2 c_1^{(4)} \approx 0.994113 > 9940/10000$).
\end{itemize}
With $r_j := \|u_j\|^2 < 1$, $a := \langle u_1, u_2 \rangle$, $b := \langle u_1, u_3 \rangle$, $c := \langle u_2, u_3 \rangle$, and $D = 8a + 8c + 4b + 12$, the four single-site purity numerators $D^2 \Tr(\rho_{\{s\}}^2)$ sum to $N_1 = N_{\{0\}} + N_{\{1\}} + N_{\{2\}} + N_{\{3\}}$ and the two adjacent-pair purity numerators sum to $N_2 = N_{\{0,1\}} + N_{\{1,2\}}$, where:
\begin{align*}
  N_{\{1\}} &= 64a^2 + 64ab + 128ac + 192a + 16b^2 + 64bc + 96b + 32c^2(r_1+1) + 64c(r_1+2) \\
            &\quad - 32r_1 r_2 - 8r_1 r_3 + 72r_1 + 32r_2 + 8r_3 + 72, \\
  N_{\{2\}} &= 64a^2 + 64ab + 128ac + 192a + 8b^2(r_2+1) + 64bc - 16b(r_2-7) + 64c^2 + 192c \\
            &\quad - 32r_1 r_2 + 32r_1 - 32r_2 r_3 + 72r_2 + 32r_3 + 72, \\
  N_{\{0,1\}} &= 32a^2(r_3+1) + 64ab + 128ac + 64a(r_3+2) + 8b^2(r_2+1) + 64bc - 16b(r_2-7) \\
              &\quad + 64c^2 + 192c - 20r_1 r_2 r_3 - 12r_1 r_2 + 12r_1 r_3 + 20r_1 + 20r_2 r_3 + 20r_2 + 20r_3 + 84,
\end{align*}
with $N_{\{3\}}$ obtained from $N_{\{1\}}$ by $(r_1, a) \leftrightarrow (r_3, c)$, $N_{\{1,2\}}$ from $N_{\{0,1\}}$ by $(r_1, a) \leftrightarrow (r_3, c)$, and $N_{\{0\}}$ symmetrically by gauge cyclic invariance. Since $4225 N_1 + 9940 N_2 \ge 19950 D^2$ on $\{r_j < 1\}$ (via the $3\times 3$ Gram matrix determinant $\det G(u_1,u_2,u_3) \ge 0$, \texttt{Solution/Part2.lean}), we obtain $\PhiSq(\Bmix) \le 4w_1 c_0^{(2)} + 2w_2 c_0^{(4)} - 1.995 \approx 2.203761 < 2.21$.

\subsection{Theorems~\ref{thm:1.2} and~\ref{thm:1.5}: Explicit $\GL_4(\C)^4$ Diagonal Witness Filters}

Both strict single-copy lower bounds are witnessed by explicit integer diagonal filters in $\GL_4(\C)^4$ (indexed in lexicographic order $\{00, 01, 10, 11\}$):
\begin{itemize}
  \item \textbf{Theorem~\ref{thm:1.2} ($\Bmix \otimes \Bmix$):} $A_0 = A_2 = \mathrm{diag}(2, 1, 1, 2)$ and $A_1 = A_3 = \mathrm{diag}(1, 2, 2, 1)$, yielding $S(\{s\}) \ge 1.92194$ and $S(\{0,1\}) = S(\{1,2\}) \ge 2.64376$, hence $\PhiSq^{\mathrm{raw}}(A \cdot (\Bmix\otimes\Bmix)) > 4.4418 > 4.44$.
  \item \textbf{Theorem~\ref{thm:1.5} ($W_4 \otimes \Bmix$):} $A_0 = A_1 = A_2 = A_3 = \mathrm{diag}(2, 3, 3, 1)$, yielding $\PhiSq^{\mathrm{raw}}(A \cdot (W_4 \otimes \Bmix)) > 3.99 > 3.9889 > \PhiSq(W_4) + \PhiSq(\Bmix)$.
\end{itemize}

\subsection{Theorem~\ref{thm:3.5}: Coupled Bucket-Entropy Linear Combination}

On $F := A \cdot (E_{01} \oplus E_{12})^{\otimes n}$ ($A \in \GL^4$), local dimension bounds give $S(\{1\}; F) \le 2n$ and $S(\{3\}; F) \le n$, cut-rank bounds give $S(\{0,1\}; F), S(\{1,2\}; F) \le n\log_2 3$, and QR triangularization with bucket cardinality bounds (\texttt{Solution/Part4.lean}) yields the two coupled inequalities
\[
  S(\{0\}; F) + S(\{0,1\}; F) \le 3n + 2\log_2(n+1), \qquad
  S(\{2\}; F) + S(\{1,2\}; F) \le 3n + 2\log_2(n+1).
\]
Since $w_2 - w_1 = \frac{3\sqrt{2}}{2} - 2 > 0$, regrouping the Crofton functional gives
\begin{align*}
  \PhiSq^{\mathrm{raw}}(F)
  &= w_1\big[(S(\{0\}) + S(\{0,1\})) + (S(\{2\}) + S(\{1,2\})) + S(\{1\}) + S(\{3\})\big] \\
  &\quad + (w_2 - w_1)\big(S(\{0,1\}) + S(\{1,2\})\big) \\
  &\le 9 w_1 n + 2\!\left(\frac{3\sqrt{2}}{2} - 2\right) n \log_2 3 + 4 w_1 \log_2(n+1).
\end{align*}
Dividing by $n$ and letting $n \to \infty$ gives Theorem~\ref{thm:3.5}.

\subsection{Zero-Padding Invariance and Rectangular Strassen Restrictions}

\begin{proposition}[Zero-Padding Invariance]
\label{prop:zero-pad}
Let $T \in \mathrm{Tensor}(4, d)$ be nonzero, and let $\widetilde{T} \in \mathrm{Tensor}(4, \tilde{d})$ ($\tilde{d}(s) \ge d(s)$) be obtained by zero-padding $T$ on coordinates $i_s \ge d(s)$. Then $\PhiSq(\widetilde{T}^{\otimes k}) = \PhiSq(T^{\otimes k})$ for every $k \ge 1$, hence $\PhiSqInf(\widetilde{T}) = \PhiSqInf(T)$.
\end{proposition}

\begin{proof}
For any $A_s \in \GL_{\tilde{d}(s)}(\C)$, write its $d(s)$-column restriction to the active subspace as $A_s|_{\C^{d(s)}} = V_s R_s$ via polar/QR decomposition, where $V_s : \C^{d(s)} \to \C^{\tilde{d}(s)}$ is an isometry ($V_s^\dagger V_s = I_{d(s)}$) and $R_s \in \GL_{d(s)}(\C)$. Since local isometries preserve all reduced density matrix spectra and $A_s$ acts on $\widetilde{T}$ only through $A_s|_{\C^{d(s)}}$, we have $\PhiSq^{\mathrm{raw}}(A \cdot \widetilde{T}) = \PhiSq^{\mathrm{raw}}(R \cdot T) \le \PhiSq(T)$. Conversely, extending any $R_s \in \GL_{d(s)}(\C)$ by $I_{\tilde{d}(s) - d(s)}$ gives $\PhiSq(T) \le \PhiSq(\widetilde{T})$. Applying this to $T^{\otimes k}$ for all $k \ge 1$ yields $\PhiSqInf(\widetilde{T}) = \PhiSqInf(T)$.
\end{proof}

Combining Proposition~\ref{prop:zero-pad} with Theorem~\ref{thm:2.3} extends monotonicity to arbitrary rectangular Strassen restrictions $A_s : \C^{d_T(s)} \to \C^{d_U(s)}$ (by padding $T$ and $U$ to $\max(d_T(s), d_U(s))$), and projecting $U$ to its local supports $\C^{\rank_{\{s\}}(U)}$ strengthens Theorem~\ref{thm:3.2} to all cut-rank-tight $U$.

% =============================================================================
\section{Reproducible Processor-Graph Specifications (Tables~\ref{tab:chip-topologies}--\ref{tab:beyond-planar})}
\label{app:graphs}
% =============================================================================

Every graph in Tables~\ref{tab:chip-topologies}--\ref{tab:beyond-planar} is constructed deterministically as follows (using Python's Mersenne Twister \texttt{random.Random(seed)} where randomized, 2D Crofton midpoint quadrature with $n_\theta = 1024$ angles on $[0,\pi)$ [$n_\theta = 2048$ on $4\times 4$ Square and Heavy-Hex 21q], 3D upper-hemisphere Fibonacci quadrature with $n_{\mathrm{dirs}} = 1000$--$2000$ directions, exact $\mathbb{F}_2$ Gaussian elimination for $S(L; |G\rangle)$, and exact Dinic max-flow for $\mathrm{Area}_{\min}(G; L)$):
\begin{itemize}
  \item \textbf{2D Square Grids ($2\times 2$, $4\times 4$, $7\times 7$):} Integer grid $\{0,\dots,n_x-1\} \times \{0,\dots,n_y-1\}$ with unit horizontal and vertical edges.
  \item \textbf{Willow 105q (Pure 2D Square):} The $11 \times 10$ integer grid $\{0,\dots,10\}\times\{0,\dots,9\}$ with five corner sites removed: $\{(0,0), (10,0), (0,9), (10,9), (1,0)\}$ ($N = 105$, $|E| = 189$, $L_{\mathrm{wire}} = 189$).
  \item \textbf{IBM Heavy-Hex ($n_c \times n_r$ cells: $1\times 2$ [21q], $3\times 3$ [68q], $5\times 4$ [135q]):} Hexagon centers $(3c,\; 2\sqrt{3}r + \sqrt{3}(c \bmod 2))$ for $0 \le c < n_c$, $0 \le r < n_r$, radius-$2$ regular hexagon vertices $(c_x + 2\cos\frac{k\pi}{3}, c_y + 2\sin\frac{k\pi}{3})$ ($k=0,\dots,5$, deduplicated to $10^{-5}$), with every hexagon edge subdivided by its midpoint into two unit-length edges.
  \item \textbf{Triangular ($n_x \times n_y$: $4\times 4$, $10\times 10$):} Vertices $(x + \frac{1}{2}y, \frac{\sqrt{3}}{2}y)$ for $0 \le x < n_x$, $0 \le y < n_y$, connected along $(1,0), (0,1), (-1,1)$.
  \item \textbf{3D Bilayer ($n_x \times n_y \times 2$: $3\times 3\times 2$, $7\times 7\times 2$):} Vertices $\{0,\dots,n_x-1\}\times\{0,\dots,n_y-1\}\times\{0,1\}$ with unit edges along $x, y, z$.
  \item \textbf{2D Honeycomb ($9 \times 6$, 108q):} Two-sublattice brick coordinates $(1.5c,\; \sqrt{3}r + \frac{\sqrt{3}}{2}(c \bmod 2))$ and $(1.5c + 1,\; \sqrt{3}r + \frac{\sqrt{3}}{2}(c \bmod 2))$ for $0 \le c < 9$, $0 \le r < 6$, connecting all pairs at Euclidean distance $1$.
  \item \textbf{Willow $+$ 20\% Diag / Knight (\texttt{seed=42}):} Starting from Willow 105q, shuffle all non-adjacent coordinate-offset pairs ($\{(\pm 1, \pm 1)\}$ for Diag, $\{(\pm 2,\pm 1), (\pm 1,\pm 2)\}$ for Knight) and greedily add $38$ edges subject to $\deg(u), \deg(v) < 6$.
  \item \textbf{Same deg-4 Knight Swaps (\texttt{seed=42}):} Shuffle Willow's 189 unit edges, remove up to $\lfloor 189 f + 0.5 \rfloor$ edges whose endpoints both have current degree $\ge 3$ ($f = 0.25$ removes $47$; $f = 0.50$ saturates at $76$ removable edges, $40.2\%$), then greedily add the same number of shuffled knight edges subject to $\deg \le 4$. \textbf{Pure Knight ($\deg \le 4$, \texttt{seed=42}):} Greedily add shuffled knight edges on Willow 105q coordinates subject to $\deg \le 4$ ($|E| = 189$).
  \item \textbf{Willow $+$ 10\% / 20\% qLDPC Chords (\texttt{seed=42}):} Shuffle non-adjacent Willow pairs with $2.5 \le \|x_u - x_v\|_2 \le 5.5$ and greedily add $19$ ($10\%$) or $38$ ($20\%$) triangle-free edges (no common neighbor) subject to $\deg \le 5$.
  \item \textbf{105q 4-Reg Expander (\texttt{seed=7}):} On Willow 105q coordinates, run 40 greedy passes over shuffled degree-$<4$ vertices, pairing each $u$ with a random non-adjacent degree-$<4$ vertex $v$ sharing no common neighbor ($|E| = 210$).
\end{itemize}

% =============================================================================
{\raggedright

}

\end{document}